\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array,enumitem,xcolor,fancyhdr}
\usepackage{titlesec,placeins,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=4pt,hypcap=true]{caption}
\definecolor{ink}{HTML}{123752}
\definecolor{accent}{HTML}{08645D}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Yiping Liu},pdftitle={Logarithmic-Query Information-Theoretic PIR and Short-Key Full-Threshold Distributed Point Functions from PRGs},pdfkeywords={Distributed point functions, function secret sharing, private information retrieval, pseudorandom generators, full-threshold privacy, Lean 4}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist{leftmargin=1.65em,itemsep=2pt,topsep=4pt}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.8em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .8ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex}{.7ex}
\titlespacing*{\paragraph}{0pt}{1.5ex plus .4ex}{.7em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\bits}[1]{\{0,1\}^{#1}}
\newcommand{\Ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\Adv}{\mathsf{Adv}}
\newcommand{\Ans}{\mathsf{Ans}}
\newcommand{\Gen}{\mathsf{Gen}}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Maj}{\mathsf{Maj}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\code}[1]{{\small\ttfamily #1}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cC}{\mathcal C}

\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}

\newcommand{\cB}{\mathcal B}
\newcommand{\artifacturl}{https://github.com/He-Ren/ShortKeyDPF}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17.6}{21}\selectfont\bfseries\color{ink}
Logarithmic-Query Information-Theoretic PIR\\[2pt]
and Short-Key Full-Threshold\\[2pt]
Distributed Point Functions from PRGs\par}
\vspace{10pt}
{\large\bfseries Yiping Liu\par}
\vspace{2pt}
Tsinghua University\par
{\small\href{mailto:liu-yp23@mails.tsinghua.edu.cn}{\texttt{liu-yp23@mails.tsinghua.edu.cn}}\par}
\vspace{6pt}
{\small 17 December 2026 \enspace$\cdot$\enspace Revised 18 December 2026%
  \renewcommand{\thefootnote}{}%
  \footnote{\hangindent=1.8em\relax First posted on Hexagon as
    \href{https://hexagonmath.org/2612.03547v1}{hexagon:2612.03547}
    (17 December 2026).\newline
    Lean~4 proofs and experimental code are available at
    \href{\artifacturl}{\texttt{\artifacturl}}.}%
  \addtocounter{footnote}{-1}}\par
\vspace{4pt}
{\small\itshape Predominantly AI-generated work\par}
\end{center}
\begin{abstract}
We construct a one-round information-theoretic private information
retrieval (PIR) protocol for every fixed number $m\ge 2$ of servers and
every fixed $\varepsilon>0$. Each server receives $O_{m,\varepsilon}(\log N)$
bits and returns $O_{m,\varepsilon}(N^\varepsilon)$ bits for an $N$-bit
database. Reconstruction is exact and any $m-1$ servers have perfect
privacy. The construction assigns positions to overlapping groups and
counts comparison cells modulo two. The resulting weights retain their
marginals when groups are deleted, which bounds the degree of a shift
polynomial while keeping the query alphabet polynomial in $N$.

We give two full-threshold distributed point functions (DPFs) from
pseudorandom generators (PRGs) with $\kappa$-bit seeds. The first shares
PIR queries on directed edges. Its key length is
$O_{m,\varepsilon}(\kappa\log N+N^\varepsilon)$ bits per party.
For each fixed polynomial bound on $N$ in $\kappa$, this gives polynomial
time and $O(\kappa\log N)$-bit keys. The second shares tree roots
recursively and compresses their corrections to give
$O(\log N+m\kappa)$-bit keys with potentially exponential local work.
Both reconstruct perfectly and yield one-bit PIR replies in their
respective time models. We give finite security reductions and verify
the main finite results in Lean~4.
\end{abstract}
\medskip
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\section{Introduction}
\suppressfloats[t]
Can a client retrieve a bit privately with logarithmic-length queries
when every server but one may collude? For every fixed $m\ge2$ and
$\varepsilon>0$, we obtain perfect privacy with $O(\log N)$ query bits
and $O(N^\varepsilon)$ answer bits per server. With three servers this
reduces the answer exponent from $2/3+\eta$ in
\cite[Corollary~2]{BI} to any positive constant at the same query length,
as \cref{tab:pir} shows.

Our distributed point function compiler treats a complete query as an
address. It enumerates $2^q$ addresses for a $q$-bit query, so logarithmic
upload keeps this step polynomial in $N$. Even $q=O(\log^2 N)$ would
allow superpolynomial work.

\begin{table}[tbp]
\centering
\caption{Information-theoretic PIR with perfect privacy against $m-1$ servers.}\label{tab:pir}
\small
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Protocol & Upload per server & Reply per server & Total bits\\
\midrule
Beimel--Ishai~\cite{BI} & $O(\log N)$ & $O(N^{1-1/m+\eta})$ & $O(N^{1-1/m+\eta})$\\
\textbf{Short queries} (\cref{thm:pir}) & $O(\log N)$ & $O(N^\varepsilon)$ & $O(N^\varepsilon)$\\
\midrule
Ragavan~\cite[Thm.~8.8]{Ragavan} & \multicolumn{2}{c}{combined bound} & $2^{O_m(J^{1+\lceil\log m\rceil})}$\\
Zyskind~\cite[Thm.~1.1]{ZPIR} & \multicolumn{2}{c}{combined bound} & $2^{O_{m,\eta}(J^2)}$\\
Zyskind~\cite[Thm.~1.1]{ZFast} & \multicolumn{2}{c}{combined bound} & $2^{O_{m,\eta}(J^2)}$\\
\textbf{Direct folding} (\cref{app:fold}) & $2^{O_m(J^2)}$ & $2^{O_m(J^2)}$ & $2^{O_m(J^2)}$\\
\bottomrule
\end{tabular*}
\par\smallskip
{\footnotesize\raggedright
All rows are one-round protocols for a replicated $N$-bit database.
Here $J=\log_2(\log_2 N+2)$ and $m\ge 2$, $\eta,\varepsilon>0$ are fixed.
With polynomial preprocessing, \cite{ZFast} gives $O_{m,\eta}(N^\eta)$ online time.
The last row is a variant of~\cite{ZPIR} with the same total bound.\par}
\end{table}

Our construction assigns positions to overlapping groups. Deleting a
group can change the winners at many positions. Counting assignments
modulo two makes deletion preserve all weighted counts, allowing us to
use the polynomial method of \cite{Ragavan} with a polynomial-size query
alphabet.

\subsection{Results and models}
All logarithms are to base two. Write $\F$ for the binary field. Addition
of bit strings denotes coordinatewise XOR. For the main construction
$n\ge1$, $N=2^n$, and the database is a function $D:\bits n\to\F$.
The $m\ge2$ parties have fixed, publicly known roles numbered from $0$ to
$m-1$. We charge all transmitted bits, including a fresh copy of each common
field sent to each party. We assume private delivery to each party and
static, passive corruption. Full threshold means that every proper subset
has privacy, including a coalition of size $m-1$.

\begin{definition}[Linear PIR]\label{def:pir}
On target $a$ and uniform private tape $\rho$ from a nonempty finite set,
the client computes queries $Q_i\in\bits q$ and coefficients
$c_i\in\F^B$ for each server $i$. A deterministic server returns
$\Ans_i(D,Q_i)\in\F^B$, linear in $D$ for every fixed query.
For all $D,a,\rho$, the client recovers
$\sum_i\ip{c_i}{\Ans_i(D,Q_i)}=D(a)$, where the brackets denote the binary
inner product. For each missing server $h$ and targets $a,a'$, we require a
permutation of the tapes that preserves every query except possibly $Q_h$
when passing from $a$ to $a'$. This implies perfect privacy by coupling.
\end{definition}

\begin{theorem}[Information-theoretic PIR with logarithmic upload]\label{thm:pir}
For every $m\ge2$ and integer $k\ge1$ there is an integer $C=C(m,k)\ge1$
such that for every $n\ge1$ a one-round PIR as in \cref{def:pir} exists with
\begin{equation}\label{eq:short}
 n\le q\le Cn,\qquad B^k\le C\,2^n .
\end{equation}
For arbitrary database length $N\ge2$, one may take $n=\lceil\log N\rceil$
and $B^k\le 2CN$. Conversely, every scheme in \cref{def:pir} on $N$ bits
satisfies $N\le m2^q B$.
\end{theorem}

For example, $k=4$ permits fourth-root answers even when two of three
servers collude. For fixed $m$ and $k>1$ the counting bound forces
$q\ge(1-1/k)\log N-O_{m,k}(1)$. Our query length has the right order in
this regime. The explicit two-server constant is
$C_2(k)=2^{O(k\log^2(2k))}$ by \cref{lem:cover}. The constants for
additional servers grow rapidly under composition. Choosing
$k$ as a growing function of $n$ does not give a uniform logarithmic bound.

\begin{definition}[Full-threshold distributed point function]\label{def:dpf}
For a hidden address $a$ and bit $\beta$, a dealer runs $\Gen(a,\beta)$ once
and privately delivers one key $K_i$ to each party. Party $i$ locally
computes a bit $\Eval_i(K_i,x)$ at an arbitrary public address $x$. For
every tape and every $x$ we require
\[
    \sum_i \Eval_i(K_i,x)=\beta\,\Ind{x=a}.
\]
The indicator is one if its condition holds and zero otherwise. A distinguisher (also called a privacy test)
chooses two address--payload pairs and receives the keys held by its
coalition for one pair. Its advantage is the absolute difference in acceptance
probabilities. The distinguisher may keep its randomness and state. It receives no
additional oracle for local evaluation.
\end{definition}

Our computational bounds are finite reductions. A pseudorandom generator
(PRG) is a deterministic map on $\kappa$-bit seeds whose output on a uniform
seed should be indistinguishable from a uniform string of the same output
length. Write $\delta$ for an upper bound on
\[
  \left|\mathbb E_{s} \mathcal D(G(s))-\mathbb E_{u}\mathcal D(u)\right|
\]
for each of the indicated distinguishers $\mathcal D$, where $s,u$ are uniform on their
respective alphabets. A test value in $[0,1]$ represents an acceptance
probability over its internal randomness. Tests depend on the coalition
and adversary. We use the usual PRG assumption only when their running
time and the output length are polynomial in $\kappa$. Exact uniform choices from
finite index sets can use rejection sampling. A polynomial cutoff adds
a negligible sampling error in a strict running-time model.

\begin{theorem}[Algorithm 1, directed-edge DPF]\label{thm:edge}
Given the PIR of \cref{thm:pir}, a generator with $\kappa$-bit seeds and
$2\kappa+2+B$ output bits gives a full-threshold DPF with perfect
reconstruction. Its per-party length and privacy bound are
\begin{equation}\label{eq:edge}
 L_1=2(m-1)\bigl(\kappa+q(\kappa+2)+B\bigr),\qquad
 \Adv_1\le 4(m-1)(q+1)\delta .
\end{equation}
Here $\delta$ bounds the one-sided tests of \cref{sec:edges}.
If $2^n\le\kappa^k$ and $\kappa\ge1$, then
$L_1\le2(m-1)(1+4C)\kappa n$.
\end{theorem}

For any fixed $\varepsilon>0$, taking $k\ge1/\varepsilon$ gives
$L_1=O_{m,\varepsilon}(\kappa\log N+N^\varepsilon)$.
For each fixed polynomial cap $N\le\kappa^c$, choose an integer $k\ge c$
with $k\ge1$. The public construction and the local procedures described
below then run in polynomial time in $\kappa$. The degree of this polynomial
depends on the cap. We prove the required stretch reduction explicitly in
\cref{cor:stretch}. The reduction in \eqref{eq:edge}
charges advantage for the resulting long generator.

\begin{theorem}[Algorithm 2, recursive root-sharing DPF]\label{thm:rec}
For $m\ge2$ and $\kappa\ge1$, a generator from $\kappa$ to $2\kappa+2$
bits suffices for perfect reconstruction and the following bounds when
party $h$ is missing. Write $T$ for the uncompressed correction length
in \eqref{eq:common-length}.
\begin{align}
 L_2&=2n+(4m-1)\kappa+2\lceil\log(T+1)\rceil+2
       \le 5(n+1+m\kappa),\label{eq:root}\\
 \Adv_2&\le(2n+4\min(m-2,h)\kappa)\delta+2^{1-\kappa}.\label{eq:advroot}
\end{align}
Generation and local evaluation may take exponential time.
\end{theorem}

\begin{corollary}[One-bit answers]\leavevmode\phantomsection\label{cor:pir}%
In the time model of each construction $j\in\{1,2\}$, a one-round PIR
uses $m(L_j+1)$ bits in total, with the corresponding privacy bound on
the queries.
\end{corollary}
\begin{proof}
The client uses $\beta=1$ and sends key $K_i$ as query $i$. Server $i$
returns $\sum_xD(x)\Eval_i(K_i,x)$. Interchanging two finite sums in the
XOR of the answers gives $D(a)$. A query test is a key test with both
payloads fixed to one. The accounting counts all $m$ keys and $m$ bits.
\end{proof}

\begin{remark}[Computational scope]
In Algorithm~1, polynomial time in $\kappa$ uses a fixed polynomial domain
cap. Algorithm~2 allows $n=\log N$ polynomial in $\kappa$ and measures
security against efficient distinguishers given only the keys. Such a
distinguisher has to pay for any evaluation it performs. When $N$ is
superpolynomial in $\kappa$, this guarantee need not cover all observers
running in time polynomial in $N$.
\end{remark}

\paragraph{What computational privacy buys.}
Even with unlimited local work, perfect full-threshold privacy in
\cref{def:dpf} requires at least $N$ bits per fixed-length key.
To see this, let $Y_i$ be party $i$'s vector of evaluations at all $N$
inputs, and let $Z_i$ be the XOR of the other vectors. The laws of $Y_i$
and $Z_i$ are separately independent of the secret. For payload zero
they coincide, while for payload one they differ by translation by the
unit vector at $a$. Hence the law of $Y_i$ is invariant under every
unit translation, so it is uniform on $\F^N$. A key determining it
requires at least $N$ bits. This argument uses both payloads.
See also \cite[Theorem~6.1, converse]{ZPIR} for the coalition obstruction.
Algorithm~2 obtains the additive key bound with computational privacy.
Efficient generation and evaluation at this length remain open here.

\subsection{Context and comparison}
\paragraph{Private information retrieval.}
Chor, Goldreich, Kushilevitz and Sudan introduced multi-server
PIR~\cite{CGKS}. \Cref{tab:pir} separates two objectives.
For total communication, Ragavan~\cite[Theorem~8.8]{Ragavan} and
Zyskind~\cite[Theorem 1.1]{ZPIR} obtain asymptotically smaller bounds
than any fixed positive power of $N$. For logarithmic upload,
Beimel and Ishai~\cite[Corollary 2]{BI} obtain an answer exponent
$u/m+\eta$ for $u<m$ colluding servers. Setting $u=m-1$ gives the first
row. Our construction decouples the answer exponent from this ratio.

We adapt Ragavan's shift identity~\cite[Lemma~4.4 and Theorem~4.5]{Ragavan},
using multilinear coefficients in place of selector tables. Weighted
assignments to overlapping groups give a design with few query labels.
Our parameters allow repeated server splitting.
For fixed $m$, the upload constant must depend on the answer exponent.
Group the servers into two nonempty sets. Each set hides the target and
can concatenate its queries and answers. For $\log N\ge c_2\log(mB+2)$
with an absolute $c_2$, \cite[Theorem~11.9(3)]{Ragavan} gives expected upload per group
$\Omega(\log^2 N/\log(2+mB/\log N))$. In particular, linear reconstruction
with $B=N^{o(1)}$ precludes logarithmic upload.

\paragraph{What changes with three servers?}
For privacy against two, \cref{thm:pir} reduces the answer exponent from
$2/3+\eta$ to any fixed $\varepsilon>0$ at logarithmic upload.
For total communication, Ragavan~\cite[Theorem~8.8]{Ragavan} gives a
cubic exponent in $J$. Both Zyskind~\cite{ZPIR} and the direct variant
in \cref{app:fold} give a quadratic exponent by successive insertions
using masked products and a homogenized row polynomial. Zyskind also
obtains $O_{m,\eta}(N^{1+\eta})$ server time.

With polynomial preprocessing, Zyskind~\cite[Theorem~1.1]{ZFast} achieves
$O_{m,\eta}(N^\eta)$ online time at the same asymptotic communication bound.
The $O(\log N)$ bits in \cite[Section~6.2]{ZFast} address one table entry.
The complete query in \cite[Sections~4 and~5.3]{ZFast} supplies masks for many
pairs of labels. Our DPF compiler enumerates all possible \emph{complete}
queries, so it uses the logarithmic bound of \cref{thm:pir}.

\paragraph{Distributed point functions.}
A DPF~\cite{GI} is the point-function primitive of function secret
sharing (FSS)~\cite{BGI}. It lets a client read a private database
location by PIR or write to a hidden location, as in Riposte's anonymous
messaging system~\cite{Riposte}. Related uses include private histogram
aggregation in Poplar~\cite{Poplar} and private memory access in
Floram~\cite{Floram}. Full threshold gives \emph{anytrust} privacy
against passive collusion whenever at least one server is honest.
Malicious-client checks require additional mechanisms.

We use the two-party tree of~\cite{BGI2} with two different leaf functions.
\Cref{tab:dpf} compares full-threshold constructions. Goel, Wang and Wang~\cite{GWW} and Shi et al.~\cite{Shi} address a growing
number of parties. Our short-query family fixes $m$ and
$\varepsilon$ before choosing the constants.

\begin{table}[tbp]
\centering
\caption{Full-threshold DPFs on a domain of size $N$.}\label{tab:dpf}
\small
\renewcommand{\arraystretch}{1.23}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcl@{}}
\toprule
Construction & Assumption & Bits per party & Scope\\
\midrule
Boyle et al.~\cite{BGI} & PRG & $O_m(\kappa\sqrt N)$ & Fixed $m$, bit output\\
Goel et al.~\cite{GWW} & OWF & $O_\kappa(m^3 N^{1/2+\eta})$ & Expected size\\
Shi et al.~\cite{Shi} & PRG & $\widetilde O_\kappa(\sqrt m\,N^{1/2+\eta})$ & Growing $m$\\
Cong et al.~\cite{COP} & LWE & $O_\kappa(m\log^2 N)$ & Full evaluation\\
Zyskind~\cite{ZOWF} & OWF & $O_{m,c}(\kappa\log N)$ & Concurrent, $N\le\kappa^c$\\
\midrule
\textbf{Algorithm 1} & PRG & $O_{m,c}(\kappa\log N)$ & $N\le\kappa^c$\\
\textbf{Algorithm 1} & PRG & $O_{m,\varepsilon}(\kappa\log N+N^\varepsilon)$ & Fixed $m,\varepsilon$\\
\textbf{Algorithm 2} & PRG & $O(\log N+m\kappa)$ & Exponential work\\
\bottomrule
\end{tabular*}
\par\smallskip
{\footnotesize\raggedright
$O_\kappa$ suppresses polynomial factors in the security parameter.
The tilde also suppresses polylogarithmic factors. The parameters
$\eta,\varepsilon>0$ are arbitrary constants. OWF denotes a one-way
function and LWE denotes learning with errors. In the two rows with
$N\le\kappa^c$, we compare one-bit outputs for fixed $m\ge3$ and $c>0$.
We write $\kappa$ for the security parameter (the PRG seed length here).\par}
\end{table}

For Cong, Orsini and Pohle, \cref{tab:dpf} gives the key size
from~\cite[Table~1]{COP}. \Cref{tab:costs} counts rounds in their
distributed protocol with block size $b=1$ and payload scaling~\cite[Sections~5.2--5.3]{COP}.
For group-valued outputs with public parameters,
Zyskind~\cite[Theorems~5.2 and~6.2]{ZDPF} obtains cube-root and fourth-root
dependence on $N$ under DDH and SXDH, respectively, for constant $m$.
Yang and Shi~\cite[Theorem~4.5]{YS} obtain a sixth-root exponent under
SXDH for pairings with iterated target-group multiplication in $\mathrm{NC}^1$.
Their scheme uses public parameters, returns a group encoding and allows
negligible full-domain correctness error.

\paragraph{Concurrent work.}
Zyskind~\cite{ZOWF} also uses two-party DPFs to hide shares of linear
reconstruction weights. His initial version handles table addresses
separately, giving $O_{m,\varepsilon}((\kappa+\ell)N^\varepsilon)$ bits
per party for an $\ell$-bit payload. The 18 December revision
\cite[Theorems~1.1 and~1.2]{ZOWF} uses the complete query as one DPF
address and packs the weights into the payload, as in Algorithm~1.
For fixed $m\ge3$ and $\varepsilon>0$ and polynomially bounded $N,\ell$
in $\kappa$, both constructions use
$O_{m,\varepsilon}(\kappa\log N+\ell N^\varepsilon)$ bits per party
for XOR sharing (see \cref{sec:fss}).
For one bit and $N\le\kappa^c$, taking $\varepsilon\le1/c$ gives the
matching bounds in \cref{tab:dpf}.

Zyskind obtains short queries via error-correcting codes and also supports
exact integer addition and efficiently represented finite abelian groups.
Our short queries come from counting comparison cells modulo two in
overlapping groups. This gives the information-theoretic PIR of
\cref{thm:pir} independently of the DPF application.
Both of our DPFs use a single dealer and only a PRG.
Algorithm~1 has large constants and enumerates a query table.
Algorithm~2 can take exponential local work. These are feasibility results.

\paragraph{Generation and evaluation costs.}
The time comparison in \cref{tab:costs} counts the operations in each
specified construction. For the rectangular grid of \cite{BGI} write
$P_\kappa(v)$ for the cost of expanding one seed to $v$ bits and put
$G_m=\kappa\sqrt N+P_\kappa(\lceil 2^{(m-1)/2}\sqrt N\rceil)$,
allowing a constant number of expansions for fixed $m$. For the
amplified constructions, let $a_0$ denote the number of base instances
and $D_{\rm base}$ the size of one base domain, separately for each row.
The table counts the calls before accounting for coding and interpolation.

\begin{table}[tbp]
\centering\small
\caption{Work in the indicated algorithms. A point evaluation returns one
share at one input. Full evaluation returns all $N$ shares.}\label{tab:costs}
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Construction & Generation & Evaluation\\
\midrule
\cite[Algs.~3--4]{BGI} & $O_m(G_m)$ for the grid & $O_m(G_m)$ per point by expanding a row\\
\cite[Section~4.4]{GWW} & $a_0$ base generations & $a_0$ full base vectors in the literal decoder\\
\cite[Thm.~A.11]{Shi} & $a_0$ base generations & $a_0D_{\rm base}$ base point calls in the displayed sum\\
\cite[Fig.~9]{COP} & Distributed protocol, $\lceil\log N\rceil$ broadcast rounds & Full evaluation, at least $N$ output writes\\
\midrule
\textbf{Algorithm~1} & $2m(m-1)(q+1)$ calls & $2(m-1)(2^{q+1}-1)$ calls per point\\
\textbf{Algorithm~2} & Up to $2^{s+t}$ collision checks & Up to $2^s$ candidates and $(m-2)2^{2\kappa}$ inner terms\\
\bottomrule
\end{tabularx}
\par\smallskip
{\footnotesize\raggedright
Algorithm~1 counts long PRG calls in addition to PIR work.
Algorithm~2 uses the parameters in \eqref{eq:common-length} and
\eqref{eq:field-width}, with the initial weight table computed separately.
These are implementation counts. Different rows use different units.\par}
\end{table}

Writing a key of length $\Omega(\sqrt N)$ already requires a polynomial
bound on $N$ for generation in time polynomial in the security parameter.
Shi et al.~\cite[Section~2.2]{Shi} explicitly impose a polynomial domain.
For fixed $m$ and $N\le\kappa^c$ with fixed $c$, Algorithm~1 reduces the
$O_m(\kappa\sqrt N)$ grid bound to $O(\kappa\log N)$.
Its polynomial evaluation time can have a much larger exponent.

\FloatBarrier
\subsection{Technical overview}\label{sec:overview}
\paragraph{A small query alphabet from overlapping groups.}
Let $n=\log N$ and regard an address as $n$ bits. A server will answer
with the coefficients of a polynomial in $n$ variables. If its degree is
at most $b$, the answer has $\sum_{j\le b}\binom nj$ bits, so we want
$b$ much smaller than $n$. In a shift construction, the client sends a
uniform vector to one server and adds a target-dependent shift to the
other copy. Each coordinate of the shift is the product of a prescribed
subset of address bits. Using every subset would require $2^n$ query
bits. We restrict the dictionary to subsets of small groups. With
linearly many groups of bounded size, its length is linear in $n$.

The difficulty is that any strict majority of groups must together
cover nearly every position, yet each factor in a monomial may use a
position at most once. Disjoint groups fail the coverage requirement.
With overlaps, one can give each position to the group with the highest
score and leave ties unused. A fixed assignment breaks the shift
identity when a winner is removed. In \cref{sec:parity} we vary the
scores instead, counting a weight for every region of the comparison
arrangement, including ties. The parities of the assignments on any
remaining groups agree exactly with the weights obtained by starting
with those groups alone. In \cref{sec:retrieval} this turns polynomial
translation into deletion of groups. The only contribution left after
adding the two replies is the requested database bit. Splitting one
server at a time then works because its query indexes a polynomial-size
table and the inner answer exponent can be chosen after the outer
query constant is fixed.

\paragraph{Why a directed edge needs a masked payload.}
Run the PIR decoder on a database containing just a single one at the
public input $x$. Each server contributes an inner product between
its response at $x$ and a coefficient vector held by the client.
A two-party DPF can hide the query and that vector on an edge if only
one endpoint is visible. A coalition missing party $h$ nevertheless
sees both endpoints of every edge among its members. We distribute
each source's coefficient vector across all of its outgoing edges,
so the share going to $h$ can absorb any change in that vector while
all internal shares stay fixed. For source $h$ itself, every edge has
a hidden endpoint. The proof in \cref{sec:edges} combines this masking
argument with perfect PIR privacy. One traversal per edge suffices to
sum over the entire query alphabet.

\paragraph{Why fingerprints need repair.}
The second construction in \cref{sec:recursion} bypasses PIR. To add a
party, it shares the right root of the preceding two-party tree as a
new point. This leaves a long common string of corrections generated
from a short input. Ranking the attainable strings in lexicographic order
would give a short index, but computing that index in a reduction could
require listing the entire support. Instead, evaluate the string as a
polynomial at a random field point. A collision would make decoding
ambiguous. The real dealer detects such points and replaces them, giving
perfect reconstruction. The reduction computes just the original
fingerprint, paying for the rare replacement in its advantage bound.
It never inverts the fingerprint. \Cref{sec:verification} records which
statements are machine-checked and which cost estimates use the paper
algorithms.

\FloatBarrier
\section{Consistent assignments by parity}\label{sec:parity}
Let $X$ be a finite set of positions and $I$ a finite set of groups.
Group $i$ is eligible at the positions in $H_i\subseteq X$. The sets
$H_i$ may overlap arbitrarily. For $S\subseteq I$ let
$H(S)=\bigcup_{i\in S}H_i$. An assignment is a tuple
$U=(U_i)_{i\in I}$ with $U_i\subseteq H_i$. Its restriction $U|_R$
sets entries outside $R$ to $\varnothing$. Write
$U(S)=\bigcup_{i\in S}U_i$ and order assignments by coordinatewise
inclusion. The zero assignment has every entry empty.

\begin{lemma}[Consistent parity weights]\label{lem:weights}
For each $S\subseteq I$ there are weights $\mu_S(U)\in\F$ on assignments
such that the following hold simultaneously.
\begin{enumerate}[label=(\roman*)]
\item $\mu_\varnothing$ is one at the zero assignment and zero elsewhere.
\item If $\mu_S(U)=1$, then $U=U|_S$, the sets $U_i$ are pairwise disjoint,
and $|H(S)\setminus U(S)|\le\max\{|S|-1,0\}$.
\item For all $R\subseteq S$ and assignments $V$,
\begin{equation}\label{eq:project}
   \sum_{U:\ U|_R=V}\mu_S(U)=\mu_R(V).
\end{equation}
\end{enumerate}
\end{lemma}

\paragraph{Why parity matters.}
Take a position eligible for two groups, as in \cref{fig:cells}. With both active, the two
strict wins and the tie each receive weight one. After deleting the second
group, the second win and the tie both become the empty assignment and
cancel. The first win survives. A probability distribution supported on
disjoint assignments could not give both groups this singleton marginal.
The example also explains why the proof must count lower-dimensional
cells.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
  \draw[->,ink,thick] (-5,0)--(5,0) node[right] {$\Delta$};
  \draw[very thick,accent] (-4.65,0)--(-.12,0) (.12,0)--(4.65,0);
  \fill[ink] (0,0) circle (2.5pt);
  \node at (-3.2,.52) {$\Delta<0$};
  \node at (0,.52) {$\Delta=0$};
  \node at (3.2,.52) {$\Delta>0$};
  \node at (-3.2,-.45) {Group 2 wins};
  \node at (0,-.45) {Tie};
  \node at (3.2,-.45) {Group 1 wins};
  \draw[->,ink] (-3.2,-.76)--(-2.15,-1.3);
  \draw[->,ink] (0,-.76)--(-1.15,-1.3);
  \draw[->,ink] (3.2,-.76)--(3.2,-1.3);
  \node[fill=ink!6,rounded corners,inner sep=5pt] at (-1.6,-1.68)
     {$\varnothing\ :\ 1+1=0$};
  \node[fill=accent!10,rounded corners,inner sep=5pt] at (3.2,-1.68)
     {$\{p\}\ :\ 1$};
\end{tikzpicture}
\caption{One position $p$ and three comparison cells. The score difference
$\Delta$ is the score of group 1 minus that of group 2. After restricting
the assignment to group 1, the two contributions to the empty set cancel
in $\F$.}\label{fig:cells}
\end{figure}

\subsection{Scores and ties}
Number the pairs $(i,p)\in I\times X$ by distinct nonnegative integers
$e(i,p)$ below $|I||X|$. Set $A=|I|+3$ and $b_{ip}=A^{e(i,p)}$.
For a rational vector $r\in\Q^I$, group $i$ has score $r_i+b_{ip}$ at $p$.
Define the tuple $W_S(r)$ by giving $p$ to $i$ exactly when
$i\in S$, $p\in H_i$ and
\begin{equation}\label{eq:race}
    r_i+b_{ip}>r_j+b_{jp}
    \quad\text{for all }j\in S\setminus\{i\}\text{ with }p\in H_j .
\end{equation}
A tie for the highest score leaves the position unassigned.

\begin{lemma}[Tied positions]\leavevmode\phantomsection\label{lem:ties}%
At most $|S|-1$ positions have two equal scores among distinct members
of a nonempty $S$, even if eligibility is ignored.
\end{lemma}
\begin{proof}
Select one tied pair per such position and draw an edge between its
members, labeled by the position. If there is an edge, take the largest
rank $e$ of any endpoint with its edge label. This rank occurs once, since
labels are distinct. Put $L=A^{e-1}$, where $e\ge1$ because the two
endpoints have different ranks. The selected edge has endpoints with
$r$-values differing by at least $(A-1)L$. Every other edge has endpoints
at distance at most $L$.

Starting at the smaller of the first two values, consider $|S|+1$
successive intervals of width $L$, open on the left and closed on the
right. Some interval contains no $r_i$ with $i\in S$. Cut the vertices at
the left end of this interval. Both parts are nonempty, and only the
selected edge crosses. Induction on the number of vertices bounds the
total by $(|S_1|-1)+(|S_2|-1)+1=|S|-1$ for the two parts $S_1,S_2$.
The edgeless case is immediate.
\end{proof}

\subsection{Odd intersections with comparison cells}
A finite list of rational affine forms on $\Q^I$ cuts the space into
\emph{cells}. Each cell is the nonempty set of points with a specified
sign, negative, zero or positive, for every form. The cells include all
dimensions. A strict system is a finite conjunction of strict affine
inequalities, possibly empty or inconsistent.

\begin{lemma}[Cell parity]\label{lem:cells}
If the truth of a strict system $P$ is constant on each cell, the number
of cells satisfying $P$ is odd exactly when $P$ has a rational solution.
\end{lemma}
\begin{proof}
Intersect the solution set with the cells after inserting each form in
turn. Initially there is a single nonempty piece if the system is
feasible, and none otherwise. Each nonempty piece is described by affine
equalities and strict inequalities. On inserting a form, it splits into
one or three nonempty pieces. Indeed, if both signs occur, the segment
between the two rational witnesses meets zero at a rational point. If
zero and a nonzero value occur, extend the segment slightly beyond the
zero endpoint. Equalities persist and all finitely many strict inequalities
remain strict for a sufficiently small positive rational extension. This
gives the opposite sign. Thus the parity never changes. At the end,
constancy identifies the nonempty intersections with the desired cells.
\end{proof}

Take as forms all differences of two scores at the same position, for the
entire set $I$, and choose one representative from every cell. Denote
the resulting list by $\cL$. Use this same list for every active set.
Define
\[
     \mu_S(U)=\sum_{r\in\cL}\Ind{W_S(r)=U}\quad\text{in }\F.
\]
The empty system in \cref{lem:cells} shows $|\cL|$ is odd.
\Cref{lem:ties} bounds the omissions for every tuple that occurs.
It remains to establish \eqref{eq:project}.

\subsection{Proving consistency by prescribing winners}
\begin{proof}[Proof of \cref{lem:weights}]
The preceding observations prove (i) and (ii). Fix $R\subseteq S$.
For each assignment $V$, examine the event
$V\subseteq W_S(r)|_R$, with inclusion understood coordinatewise.
If $V$ prescribes a win outside $R$, the event is impossible. Otherwise
it is precisely the conjunction of the strict comparisons
\eqref{eq:race} for all prescribed wins. It is constant on each cell.
Moreover,
\begin{equation}\label{eq:feasible}
   \exists r:\ V\subseteq W_S(r)|_R
   \quad\Longleftrightarrow\quad
   \exists r:\ V\subseteq W_R(r).
\end{equation}
The forward implication deletes competitors. For the reverse implication
keep the scores of the groups in $R$ and set all other $r_j$ to the same
sufficiently negative rational. This is possible because there are only
finitely many prescribed comparisons.

By \cref{lem:cells}, \eqref{eq:feasible} equates the two binary sums of
weights over all outcomes containing $V$. These sums determine the weight
of each exact outcome. In decreasing order of inclusion, subtract the
already known weights of all strict supersets. Consequently the two
histograms, one for $W_S|_R$ and one for $W_R$, agree at every $V$.
The first histogram is the left side of \eqref{eq:project}.
\end{proof}

\paragraph{Computing the weights.}
One can avoid listing cells altogether. Write $M_S(V)$ for the bit
indicating that the strict system prescribing $V$ in $S$ is feasible.
Assignments are subsets of the incidence set
$\{(i,p):p\in H_i\}$. Thus
\begin{equation}\label{eq:invert}
 M_S(V)=\sum_{U\supseteq V}\mu_S(U),\qquad
 \mu_S(U)=\sum_{V\supseteq U} M_S(V).
\end{equation}
Indeed, composing the two sums counts each interval from $U$ to $U'$
with multiplicity $2^{|U'\setminus U|}$, where the difference counts
incidences. Only $U'=U$ survives modulo two.

For completeness, feasibility uses ordinary difference constraints.
A demanded comparison is $r_j-r_i<c$ for an integer $c$.
With $s=|I|\ge1$, use an edge $i\to j$ of integer length $(s+1)c-1$.
A feasible strict system forces the sum of the original $c$'s on each
simple directed cycle to be a positive integer. Hence its transformed
length is positive. Conversely, in the absence of negative cycles, shortest
distances from a new source with zero-length arcs, divided by $s+1$,
satisfy all strict inequalities. Contradictory eligibility conditions
are rejected separately. The offsets use $O(s|X|\log(s+3))$ bits.
With $h=\sum_i|H_i|$, a table of $2^{s+h}$ bits suffices for all
$M_S$. For each $S$, the upper subset transform in \eqref{eq:invert}
can be executed by sweeping one incidence at a time, adding the entry
with that incidence present to the matching entry with it absent.
This gives a deterministic construction in
$2^{s+h}\poly(s,|X|)$ bit operations.

\FloatBarrier
\section{From assignments to private retrieval}\label{sec:retrieval}
Let $X$ now be the $n$ address coordinates. For $z\in\F^X$ and $J\subseteq X$,
write $z^J=\prod_{p\in J}z_p$ with empty product one. We use a collection of
groups $H=(H_i)_{i\in I}$ with $s=|I|$ odd. For an integer $b\ge0$ our
coverage requirement is
\begin{equation}\label{eq:cover}
 |X\setminus H(S)|+|S|-1\le b\quad
 \text{whenever } S\subseteq I,\quad 2|S|>s .
\end{equation}
The two terms pay for positions with no eligible group and for positions
lost to ties.

\subsection{A shift polynomial with few labels}
For each pair $(i,U)$ with $U\subseteq H_i$ introduce a separate query
coordinate $y_{i,U}$. Labels from different groups stay distinct even if
their subsets agree. Define
\[
 q_0=\sum_{i\in I}2^{|H_i|},\qquad
 \sigma(z)_{i,U}=z^U.
\]
For the weights of \cref{lem:weights}, put
\[
 \mathcal U_S(U)=X\setminus U(S),\qquad
 G_S(z,y)=\sum_U \mu_S(U)\,z^{\mathcal U_S(U)}
                    \prod_{i\in S} y_{i,U_i}.
\]
In particular $G_\varnothing=z^X$. Define the majority bit
$\Maj(S)=\Ind{2|S|>s}$ and its binary multilinear coefficients
$a_S=\sum_{T\subseteq S}\Maj(T)$. Our polynomial is
\begin{equation}\label{eq:poly}
       F(z,y)=\sum_{S\subseteq I}a_S G_S(z,y).
\end{equation}

\begin{lemma}[Shift identity]\label{lem:shift}
Assume \eqref{eq:cover}. The polynomial $F$ is multilinear in $z$ of
degree at most $b$ in those variables, and
\begin{equation}\label{eq:shift}
       F(z,y+\sigma(z))+F(z,y)=z^X .
\end{equation}
\end{lemma}
\begin{proof}
When $a_S\ne0$, $S$ contains a strict majority and is itself a strict
majority. For each nonzero term the exponent has size at most
$|X\setminus H(S)|+|S|-1$ by \cref{lem:weights}. This gives the degree
bound.

In expanding $G_S(z,y+\sigma(z))$, let $R\subseteq S$ index those factors
from which the $y$ variable was retained. Since all the assigned sets
are disjoint, the other factors obey
\[
 z^{\mathcal U_S(U)}\prod_{i\in S\setminus R} z^{U_i}
       =z^{\mathcal U_R(U|_R)}.
\]
The remaining expression depends only on $U|_R$. Summing by
\eqref{eq:project} yields
$G_S(z,y+\sigma(z))=\sum_{R\subseteq S}G_R(z,y)$.

To see which terms survive, introduce formal bits $v_i$ and let
$f(v)=\sum_S a_S\prod_{i\in S}v_i$. At the characteristic vector of $T$
this equals $\Maj(T)$ by binary subset inversion. Since $s$ is odd,
$f(v+\mathbf 1)+f(v)=1$ on every Boolean vector. Multilinear polynomials
are determined by these values, again by subset inversion. The coefficient
of $\prod_{i\in R}v_i$ in this last sum is $\sum_{S\supsetneq R}a_S$.
It vanishes unless $R=\varnothing$, in which case it equals one.
The same coefficients multiply $G_R$ in the left side of \eqref{eq:shift}.
\end{proof}

\subsection{The two-server PIR protocol}
Draw $Q$ uniformly in $\F^{q_0}$. Send $Q$ and $Q+\sigma(a)$ to the two
servers. For a query $Y$ and database address $x$, define a translation
\[
  \tau_x(Y)_{i,U}=\sum_{V\subseteq U}Y_{i,V}(\mathbf 1+x)^{U\setminus V}.
\]
The subset labels ensure each $Y_{i,V}$ is available. A server returns
the coefficients, indexed by $J\subseteq X$ with $|J|\le b$, of the
following polynomial in formal variables $u$:
\begin{equation}\label{eq:answer}
   P_{D,Y}(u)=\sum_{x\in\F^X}D(x)\,
                 F(\mathbf 1+x+u,\tau_x(Y)).
\end{equation}
Here $\mathbf 1$ denotes the all-ones vector. Each server sends
$B=\sum_{j=0}^b\binom nj$ bits, taking $\binom nj=0$ for $j>n$.
The client evaluates both answers at $u=a$ and adds them. Its two
coefficient vectors are $(a^J)_{|J|\le b}$.

The entire protocol uses a single shifted query pair, as summarized
in \cref{fig:pir}.
\begin{figure}[tbp]
\centering
\begin{minipage}{.975\linewidth}
\hrule height .85pt\smallskip
{\small\bfseries\color{ink}Two-server PIR}\par\smallskip\hrule\smallskip
\small
\textbf{Public parameters.} Fix a cover, the polynomial $F$ of
\eqref{eq:poly} and the order of subsets in both messages.\par
\textbf{Query.} Pick $Q$ uniformly, send $Q$ and $Q+\sigma(a)$,
and retain $a$.\par
\textbf{Answer.} At each server, form \eqref{eq:answer} using its own
query and send all coefficients of degree at most $b$.\par
\textbf{Decode.} Add the two coefficient vectors and evaluate the
resulting polynomial at $a$.
\par\smallskip\hrule height .85pt
\end{minipage}
\caption{A translation of the query shifts the target without increasing the answer degree.}\label{fig:pir}
\end{figure}
\begin{lemma}[Two-server protocol]\label{lem:pair}
The preceding protocol satisfies \cref{def:pir} with lengths $(q_0,B)$.
\end{lemma}
\begin{proof}
The first query is independent of $a$, and translation by
$\sigma(a)+\sigma(a')$ couples the second queries. Equation
\eqref{eq:answer} is linear in $D$. For $z=\mathbf 1+x+a$, the binomial
expansion for each $U$ gives
$\tau_x(Q+\sigma(a))=\tau_x(Q)+\sigma(z)$.
Thus at $u=a$ the contribution from address $x$ to the sum is
$D(x)z^X$ by \cref{lem:shift}. The product $z^X$ equals one exactly
when $x=a$. Summing proves correctness.
\end{proof}

\paragraph{A six-coordinate example.}
Take $I=\{1,2,3\}$ and
$H_1=\{1,2,3,4\}$, $H_2=\{1,2,5,6\}$, $H_3=\{3,4,5,6\}$.
Every pair covers all six positions, so \eqref{eq:cover} holds for $b=2$.
The two query lengths are $3\cdot16=48$ bits, and the response has
$1+6+15=22$ bits. In the translation, the label $(1,\{1,2\})$ collects
four terms, including $Y_{1,\varnothing}(1+x_1)(1+x_2)$.
For that label the difference of the two translated queries is
$(1+x_1+a_1)(1+x_2+a_2)$. This illustrates the role of the empty-set
label, whose shift is always one.

\subsection{Parameters for two servers}
Fix an integer $k\ge1$. To separate the two estimates, define
\[
 r=4k,\quad \lambda_r=\lceil\log r\rceil,\quad K=12k\lambda_r,\quad
 D_0=K(\lceil\log K\rceil+7).
\]
For $n\ge K$ put $g=\lfloor n/K\rfloor+1$, $s=2g+1$ and $b=3g$.

\begin{lemma}[Coverage and answer size]\label{lem:cover}
Some $s$ groups of size at most $D_0$ satisfy \eqref{eq:cover}.
They give $q_0\le 5\cdot 2^{D_0}n$ and $B^k\le 2^n$.
\end{lemma}
\begin{proof}
For each group, draw $D_0$ positions independently with replacement and
retain the distinct positions. Fix a strict majority $S$ and a set of
$g$ positions. Since $g/n\ge1/K$, the probability that all draws for $S$
miss that set is at most
\[
  (1-g/n)^{D_0g}\le 2^{-(\lceil\log K\rceil+7)g}.
\]
Here $(1-1/K)^K\le 1/2$ follows by applying Bernoulli's inequality to
the reciprocal. There are at most $2^s\binom ng$ pairs to consider.
For a bound using only integer powers, take $v=4K$. The binomial theorem,
$n\le Kg$ and $(v/(v+1))^K\ge1-K/(v+1)\ge3/4$ give
\[
 \binom ng\le v^g(1+1/v)^n\le (2v)^g=(8K)^g.
\]
This has the same order in the exponent as the familiar bound
$\binom ng\le(en/g)^g\le(eK)^g$. Since $s\le3g$, the number of pairs is at
most $2^{(\lceil\log K\rceil+6)g}$. The union bound is strictly below one.
Thus some table leaves at most $g-1$ positions uncovered by any majority.
The additional loss $|S|-1$ is at most $2g$, proving \eqref{eq:cover}.
Summing at most $5n$ label families gives the stated query bound.

For the answer length, the binomial theorem gives $Br^n\le r^b(r+1)^n$.
Since $(r/(r+1))^k\ge1-k/(r+1)\ge3/4$ and $r\le2^{\lambda_r}$,
\[
 3^n B^k\le4^n r^{bk}\le 4^n2^{\lambda_r bk}.
\]
Now $2\lambda_r bk=Kg/2\le(n+K)/2\le n$.
Using $4^n2^{n/2}\le6^n$ proves the claim.
\end{proof}

For $1\le n<K$ use one group $H_1=X$, the polynomial
$F(z,y)=y_{1,X}$, and $b=0$. Its shift is $z^X$, $q_0=2^n$ and $B=1$.
Both cases therefore admit
\begin{equation}\label{eq:constant}
 C_2(k)=5\cdot2^{D_0}+2^K=2^{O(k\log^2(2k))},\qquad
 q=C_2(k)n,\qquad B^k\le2^n .
\end{equation}
Indeed $K=O(k\log(2k))$ and $D_0=O(K\log K)$. For example, $k=4$
gives $K=192$ and $D_0=2880$. Even this reduced multiplier is large.
Any injection of queries into longer strings with a fixed left inverse
implements padding. Decode unused strings to a fixed default query.
Padding to $\max(n,q_0)$ suffices for \cref{thm:pir}.

\subsection{Adding a server without losing the exponent}
Suppose an outer protocol has $m$ servers and lengths $(q,B)$.
Pick one server $i_*$ to replace. The two new servers see the same
database $D$. For each $j\in\{1,\ldots,B\}$ they can form the virtual
database on $\bits q$
\[
                 T_j(v)=\Ans_{i_*}(D,v)_j.
\]
The client runs a two-server inner PIR with lengths $(u,J)$ on the
address $Q_{i_*}$, using independent randomness. Assume $u\ge q$.
Each new server receives just one inner query and uses it for every
$T_j$. The other servers receive padded outer queries.

\begin{lemma}[Server splitting]\label{lem:split}
The resulting protocol satisfies \cref{def:pir} with $m+1$ servers,
$u$ query bits and $BJ$ answer bits per server, allowing zero padding.
\end{lemma}
\begin{proof}
Keep one coordinate of each $J$-block for each retained server and fill
the rest with zeros. For a new server, multiply its inner coefficient
vector by the outer coefficient $c_{i_*,j}$ in block $j$. The inner
decoder first recovers $T_j(Q_{i_*})$ for each $j$. Applying the outer
decoder gives $D(a)$. Linearity follows by composition.

If a retained server is missing, apply the outer tape permutation for
this server. It preserves $Q_{i_*}$, so the inner tape can be unchanged.
If a new server is missing, apply the outer permutation for $i_*$.
For each fixed old tape, the two resulting indices into the virtual table
may differ. Apply the inner permutation for this pair of indices and
the missing new server. This triangular map of the two tapes is bijective
and preserves the complete observed query tuple.
\end{proof}

\begin{proof}[Proof of \cref{thm:pir}]
The base case follows from \cref{lem:pair,lem:cover} and the small case.
To obtain exponent parameter $k$ for $m+1$ servers, first take an
$m$-server protocol at parameter $2k$ with constant $C$. Next take the
two-server protocol for $q$ address bits at parameter $2kC$ with
constant $D'$. We have
\[
 q\le Cn,\quad B^{2k}\le C2^n,\qquad
 q\le u\le D'q,\quad J^{2kC}\le D'2^q\le D'2^{Cn}.
\]
In particular $J^{2k}\le D'2^n$. Therefore
$(BJ)^{2k}\le CD'2^{2n}$ and $(BJ)^k\le CD'2^n$.
The query length lies between $n$ and $CD'n$. This proves the induction
using \cref{lem:split}. Zero extension proves the arbitrary-length bound
since $2^{\lceil\log N\rceil}<2N$.

For the lower bound, tabulate every server's answer to every possible
query. This table must determine $D$, because for any target we may fix
one client tape and decode its bit from the table. There are $2^N$
databases and at most $2^{m2^q B}$ tables.
\end{proof}

\paragraph{Uniform implementation.}
The cover can be chosen by conditional expectation. Count the expected
number of missed majority--set pairs in the two-server construction after each partial choice of table
entries. A pair contributes zero if already hit, and otherwise
$(1-g/n)^a$ for $a$ remaining draws in its groups. Trying each next
position and minimizing this sum preserves a value below one. These
rational counts have polynomial bit length for fixed $k$. Enumerating
all pairs costs $2^{O_k(n)}$ times a polynomial factor. Since
$s+\sum_i|H_i|=O_k(n)$, the procedure following \eqref{eq:invert} has
the same form. Expanding \eqref{eq:answer} by subsets also takes
$2^{O_k(n)}$ bit operations. At each split the virtual table has $2^q$
entries, with $q=O_{m,k}(n)$. The number of splits is fixed. Hence
public preparation, client and server work are all polynomial in $N$
for each fixed $m,k$. This estimate gives no practical degree bound
independent of the chosen parameters.

\FloatBarrier
\section[Directed-edge DPF]{Algorithm 1. Directed-edge DPF}\label{sec:edges}
This section proves \cref{thm:edge}. The compiler needs the linear
reconstruction of \cref{def:pir} and a two-party DPF with vector payload.
It first writes a point function as a sum indexed by PIR servers. It then
shares the summands in a way that tolerates the exposure of both endpoints
of many two-party instances.

\subsection{A two-party tree and its one-sided test}\label{sub:tree}
We instantiate the tree of Boyle, Gilboa and Ishai~\cite[Theorem~3.3 and Figure~1, full version]{BGI2}
with one long generator and give the security accounting below.
For a $q$-bit address and a $B$-bit payload $v$, write the generator output
as
\[
        G(s)=((s_0,\theta_0),(s_1,\theta_1),\mathsf{Leaf}(s)).
\]
Here $s$ and $s_0,s_1$ have $\kappa$ bits, $\theta_0,\theta_1$ are bits, and $\mathsf{Leaf}(s)$
has $B$ bits. The first two blocks are the branching output. A state is a
seed and a control bit. The dealer starts from independent uniform roots
with controls $0,1$. Each endpoint gets its own root, and both receive
the same sequence of correction words.

At an address bit $a$, expand both current seeds. Let
$(s^e_j,\theta^e_j)$ be child $j$ of side $e\in\{0,1\}$. With $\bar a=1-a$
send the correction
\[
    \Delta=s^0_{\bar a}+s^1_{\bar a},\qquad
    f_j=\theta^0_j+\theta^1_j+\Ind{j=a}\quad(j=0,1).
\]
A parent with control $\theta$ follows branch $j$ by replacing its raw child
$(s_j,\theta_j)$ with $(s_j+\theta\Delta,\theta_j+\theta f_j)$. The dealer follows $a$
and continues with the updated pair. At the leaves, with final seeds
$s^0,s^1$, send $w=v+\mathsf{Leaf}(s^0)+\mathsf{Leaf}(s^1)$. To evaluate, an endpoint follows the
bits of its input and returns $\mathsf{Leaf}(s)+\theta w$ from the final state $(s,\theta)$.
The endpoint role is public. Its key is the root followed by the $q$
corrections and $w$, for a total of $\kappa+q(\kappa+2)+B$ bits.

\begin{lemma}[Endpoint simulation]\label{lem:tree}
The two outputs sum to $v$ at the hidden address and to zero everywhere
else. For either endpoint, replacing its key by an independent uniform
string of the same format costs at most $(q+1)\delta$ in distinguishing
advantage, for the averaged test described below.
\end{lemma}
\begin{proof}
The controls differ on the hidden path. The first step off it makes the
states identical, after which equal states stay equal. The terminal
correction therefore gives the claimed sum, for every choice of roots.

Fix the visible state on the hidden path. At a step where the other seed
is fresh uniform, replace the hidden branching output by a uniform block.
For the fixed visible expansion there is a bijection between this block
and $(\Delta,f_0,f_1,s')$, where $s'$ is the corrected hidden seed on
the retained branch. In fact $\Delta$ recovers the hidden off-path seed,
the two $f_j$ recover the hidden controls, and removing the gated
correction from $s'$ recovers the remaining raw seed. The hidden parent
control is the complement of the visible one. Thus the corrections are
uniform and the next hidden seed is uniform independently of them.
This argument works with either endpoint visible.

Replace the levels from root to leaf, ending with the hidden value of
$\mathsf{Leaf}$. At that last transition the correction $w$ becomes uniform.
For a single test choose one of the $q+1$ transitions uniformly, sample
the visible root and preceding uniform corrections, insert the appropriate
part of the challenge output at this transition, and generate the suffix
honestly. At an internal transition the challenge supplies both hidden
children, so no hidden parent seed is needed. At the last transition
it supplies just the hidden mask. The signed probability gap of this
test, multiplied by $q+1$, telescopes to the original real-to-uniform
gap. Auxiliary data, including the chosen address and payload, may be
sampled before this independent tree experiment.
\end{proof}

\begin{corollary}[Stretch from two children]\leavevmode\phantomsection\label{cor:stretch}%
Let $R_B=\lceil B/(\kappa+2)\rceil$. One can use only an expansion from
$\kappa$ to $2\kappa+2$ bits in Algorithm~1. If $\eta$ bounds the
base-generator tests below, the serialized advantage is at most
$4(m-1)(q+1)(R_B+1)\eta$.
\end{corollary}
\begin{proof}
At each of $R_B$ expansions retain the left child seed and emit the two
control bits followed by the right seed. Keep the first $B$ emitted bits
as the mask. Use one final full expansion of the retained seed for
branching. A uniform expansion gives independent uniform emitted bits
and continuation seed. For any long-output test, choose one of the
$R_B+1$ calls uniformly. Simulate earlier chunks as uniform bits, insert
the base challenge at the chosen call, then use real expansions for the
remaining suffix. The signed long-output gap is $R_B+1$ times the signed
gap of this test by telescoping. Truncation preserves uniformity. Apply
this calculation to each test in \eqref{eq:edge}.
\end{proof}

\paragraph{Bit leaves.}
A useful variant uses only the branching output and takes $\mathsf{Leaf}(s)$ to be
the low bit of $s$ for $\kappa\ge1$. After the $q$ internal transitions
the fresh hidden seed has a uniform low bit. This removes the last
transition, yielding a real-to-uniform loss $q\delta$ and a two-message
loss $2q\delta$. Algorithm~2 uses this variant.

\subsection{From a linear decoder to local keys}
For $x\in\bits n$, let $e_x$ denote the database whose only one occurs at
$x$. Define the public vector $V_i(x,u)=\Ans_i(e_x,u)$.
Running the PIR client at $a$ gives queries $Q_i$ and coefficient vectors
$c_i$. With $v_i=\beta c_i$, correctness on $e_x$ says
\begin{equation}\label{eq:row}
             \sum_i \ip{v_i}{V_i(x,Q_i)}=\beta\Ind{x=a}.
\end{equation}
Sending the coefficients themselves can leak the target. Even sharing
each $(Q_i,v_i)$ on a single edge would let a coalition containing both
endpoints reconstruct its entire contribution.

\paragraph{Generation.}
Fix one public index $p_i\ne i$ for each $i$. Sample independent uniform
$B$-bit pads $M_{ij}$ for $i\ne j$. Define
\begin{equation}\label{eq:shares}
    r_{ij}=M_{ij}+\Ind{j=p_i}
          \left(v_i+\sum_{\ell\ne i}M_{i\ell}\right)
          \qquad(j\ne i).
\end{equation}
The row sum is $v_i$. On every ordered edge $(i,j)$ with $i\ne j$,
independently generate the two keys of \cref{sub:tree} for the point
$(Q_i,r_{ij})$. Give the left key to $i$ and the right key to $j$.
In fixed neighbor order, party $i$ receives the outgoing left key and
the incoming right key for each neighbor. All instances are generated in
one dealer call.

\paragraph{Evaluation.}
Suppose a party has an endpoint key $K$ on an edge with source $i$, and
write $E(K,u)$ for that endpoint's $B$-bit output. The party computes
\begin{equation}\label{eq:fold}
             \sum_{u\in\bits q} \ip{E(K,u)}{V_i(x,u)}
\end{equation}
for this key. It adds the resulting bits over its incident edges.
The edge source determines the vector $V_i$ even for the incoming endpoint.

\Cref{fig:edge} collects the steps for a fixed ordering of the parties.
\begin{figure}[tbp]
\centering
\begin{minipage}{.975\linewidth}
\hrule height .85pt\smallskip
{\small\bfseries\color{ink}Directed-edge DPF}\par\smallskip\hrule\smallskip
\small
\textbf{Generate.} On $(a,\beta)$ run the PIR client once. For each
source $i$, split $\beta c_i$ into the $m-1$ payload shares
$r_{ij}$ of \eqref{eq:shares}.\par
\textbf{Distribute.} On every ordered edge $(i,j)$ make a fresh
two-party vector DPF for $(Q_i,r_{ij})$. Send the left key to $i$
and the right key to $j$, bundled with the party's other keys.\par
\textbf{Evaluate.} At $x$, apply \eqref{eq:fold} to each incident
endpoint using its source's public vector $V_i$. XOR the resulting bits.
\par\smallskip\hrule height .85pt
\end{minipage}
\caption{Algorithm 1 uses one dealer invocation and only local evaluation.}\label{fig:edge}
\end{figure}
\begin{proof}[Proof of \cref{thm:edge}]
Adding the two copies of \eqref{eq:fold} for an edge leaves only
$\ip{r_{ij}}{V_i(x,Q_i)}$. Summing first over destinations and then over
sources gives \eqref{eq:row}. Each party receives $2(m-1)$ endpoint
keys, proving the exact bit count. If $2^n\le\kappa^k$, then
$B\le C\kappa$ by \eqref{eq:short}. Use $\kappa+2\le3\kappa$ and
$n\ge1$ to obtain the last bound of the theorem.

For privacy, fix one missing party $h$ and first expose every other party.
There are exactly $2(m-1)$ directed edges touching $h$. Replace each
visible endpoint of these edges by a fresh uniform key in a fixed order.
At one step the test internally samples the adversary's tape, client tape,
pads, the other trees, and the uniform keys already substituted. It
uses \cref{lem:tree} for the selected endpoint and submits the joint
serialized view to the adversary. The hidden mate of that endpoint never
has to be simulated. Correlations among edge messages are preserved,
since the test knows the client tape and pad matrix. The roots of the
selected tree are fresh even conditional on those data.

We show that the resulting games for the two chosen secrets are identical.
Couple the PIR tapes by the permutation for $h$, so $Q_i=Q_i'$ for all
$i\ne h$. Conditional on the two tapes translate one pad in each such row,
\[
                M'_{ih}=M_{ih}+v_i+v'_i .
\]
This bijection preserves the uniform pad distribution. In
\eqref{eq:shares} every $r_{ij}$ with $i,j\ne h$ stays fixed, including
the pivot entry when the pivot lies inside the coalition. Thus the
fully visible edges agree with the same tree coins. The substituted keys
also agree under shared uniform coins. This proves equality of the
entire ideal views. Paying for the replacements in both worlds gives
$2\cdot2(m-1)(q+1)\delta$. Any smaller coalition is a projection.
\end{proof}

\paragraph{Three parties.}
When party 2 is missing, the coalition has both endpoint keys on
$(0,1)$ and $(1,0)$, as shown in \cref{fig:cut}. In the coupling,
translating $M_{02}$ and $M_{12}$ preserves those internal payloads.
Each of the four edges across the cut contributes one visible endpoint
to the hybrid. The same generation procedure works for every missing party.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Stealth,vertex/.style={circle,draw=ink,fill=white,thick,minimum size=7mm},
edge/.style={->,thick,ink},hidden/.style={->,thick,accent,densely dashed},font=\small]
\fill[ink!5,rounded corners] (-2.95,-.6) rectangle (2.95,.60);
\node[vertex] (a) at (-2,0) {$0$};
\node[vertex] (b) at (2,0) {$1$};
\node[vertex,draw=accent,fill=accent!7] (c) at (0,2.5) {$2$};
\draw[edge] (a) to[bend left=10] (b);
\draw[edge] (b) to[bend left=10] (a);
\draw[hidden] (a) to[bend left=11] node[left=1pt] {$r_{02}$} (c);
\draw[hidden] (c) to[bend left=11] node[right] {$r_{20}$} (a);
\draw[hidden] (b) to[bend right=11] node[right=1pt] {$r_{12}$} (c);
\draw[hidden] (c) to[bend right=11] node[left] {$r_{21}$} (b);
\draw[ink!60,dotted,thick] (-2.94,.80)--(2.94,.80);
\node[right,ink] at (3,0) {Coalition};
\node[right,accent] at (3,2.5) {Missing party};
\end{tikzpicture}
\caption{The coalition sees both halves of each solid edge and one
half of each dashed edge. The dotted line is the cut.}\label{fig:cut}
\end{figure}

\paragraph{Full-domain evaluation.}
The dealer generates $m(m-1)$ trees, using $2(q+1)$ calls to the
long-output PRG for each. Evaluating every path separately costs
$2(m-1)2^q(q+1)$ calls per party. Instead, traverse each endpoint tree
once without early termination, following
\cite[Section~3.2.3, full version]{BGI2}. A single expansion at each of the $2^q-1$
internal nodes produces both children. Each of the $2^q$ leaves needs
one further call for the payload mask. Thus a party makes exactly
\begin{equation}\label{eq:traversal}
 2(m-1)(2^{q+1}-1)
\end{equation}
long-output calls, or $O(m2^q)$. With the stretch in \cref{cor:stretch},
multiply these counts by $R_B+1$ for base-generator calls.

All $m-1$ outgoing edges at party $i$ use the same public $V_i(x,u)$
at a given leaf $u$. Visiting their leaves in the same order lets the
party compute it once and reuse it. Each incoming edge uses one of
the other sources, so $m2^q$ vector computations suffice per party.
These counts exclude binary inner products and PIR preparation.
For fixed $m,k$ we have $2^q\le N^C$, so \cref{sec:retrieval} gives
polynomial work in $N,\kappa$ for a generator with polynomial cost in
its input and output lengths.

\FloatBarrier
\section[Recursive root-sharing DPF]{Algorithm 2. Recursive root-sharing DPF}\label{sec:recursion}
The previous algorithm shares short queries and enumerates their alphabet.
We now share a tree seed instead. For each additional party this costs one
more tree whose address has $\kappa$ bits, independent of the database
length. The common correction string is long, but the number of strings
that the dealer can produce is limited by its input and coins. We exploit
this distinction without requiring the security reduction to invert a
compressed string.

\subsection{Sharing the remaining contribution}
For the bit-leaf tree of \cref{sub:tree} with common word $C$, let
$L_C(s,x)$ and $R_C(s,x)$ be its left and right evaluations on seed $s$
and address $x$. Each role fixes the starting control. All address and
seed strings have fixed-length binary representations. Put
$d=m-2$ and $\cS=\bits\kappa$.

\paragraph{Generation before compression.}
Draw independent pairs $(\ell_j,r_j)\in\cS^2$ for $0\le j\le d$.
Generate $C_0$ for $(a,\beta)$ using $(\ell_0,r_0)$. For
$j=1,\ldots,d$, generate $C_j$ for the point $(r_{j-1},1)$ using
$(\ell_j,r_j)$. All parties receive the common string
$C=C_0\Vert\cdots\Vert C_d$. Parties $0,\ldots,d$ receive respectively
$\ell_0,\ldots,\ell_d$. Party $d+1$ receives $r_d$. No other right root
is transmitted. The root pairs and the fingerprint randomness below
form a single tape for one invocation of $\Gen$.

\Cref{fig:roots} shows how a root is passed to the next tree during generation.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small,
 treebox/.style={draw=ink,rounded corners,fill=ink!4,minimum width=14mm,minimum height=8mm}]
\node[treebox] (a) at (0,0) {$C_0$};
\node[treebox] (b) at (3,0) {$C_1$};
\node (c) at (5.4,0) {$\cdots$};
\node[treebox] (d) at (8.2,0) {$C_d$};
\draw[->,ink] (-2,0)--node[above] {$(a,\beta)$} (a);
\draw[->,accent] (a)--node[above] {$(r_0,1)$}(b);
\draw[->,accent] (b)--node[above] {$(r_1,1)$}(c);
\draw[->,accent] (c)--node[above] {$(r_{d-1},1)$}(d);
\foreach \v/\j in {a/0,b/1,d/d}{
\draw[->,ink] (\v.south)--++(0,-.75) node[below] {Party $\j$ gets $\ell_{\j}$};}
\draw[->,ink] (d.east)--++(1.1,0) node[right] {$r_d$};
\end{tikzpicture}
\caption{Root sharing for $d\ge 2$. Each intermediate right root becomes
the next hidden address. Party $d+1$ receives $r_d$. Every party also
receives the same encoding of the corrections.}\label{fig:roots}
\end{figure}
\paragraph{Local evaluation.}
At address $x$, party $0$ returns $L_{C_0}(\ell_0,x)$.
Define a function $w_0:\cS\to\F$ by $w_0(u)=R_{C_0}(u,x)$.
Recursively, for $1\le j\le d$, set
\begin{align}
 y_j &= \sum_{u\in\cS}w_{j-1}(u)L_{C_j}(\ell_j,u),\label{eq:leftweight}\\
 w_j(v)&=\sum_{u\in\cS}w_{j-1}(u)R_{C_j}(v,u).\label{eq:rightweight}
\end{align}
Party $j$ returns $y_j$, and the last party returns $w_d(r_d)$.
The functions $w_j$ are defined using only common data and $x$.
In particular a later party does not need the seed of an earlier party.

\begin{lemma}[Root recursion]\label{lem:roots}
For every tape and input, the XOR of all $d+2$ outputs is
$\beta\Ind{x=a}$.
\end{lemma}
\begin{proof}
For $j\ge1$ the two-party identity at the inner point gives
\[
 y_j+w_j(r_j)=\sum_{u\in\cS}w_{j-1}(u)\Ind{u=r_{j-1}}
              =w_{j-1}(r_{j-1}).
\]
Eliminate the terms from $j=d$ down to $1$. The remaining expression is
$L_{C_0}(\ell_0,x)+R_{C_0}(r_0,x)$. It has the required value by the
outer identity. The same argument covers $d=0$.
\end{proof}

For three parties the two sums at level one select the missing right
evaluation at $r_0$. In this instance parties $1$ and $2$ can each iterate
over $\cS$ once. The cost of that loop is already exponential in the
security parameter.

\subsection{An exact code for the common word}
Each of the $n$ outer and $d\kappa$ inner branching corrections uses
$\kappa+2$ bits. Accounting also for one terminal bit per tree, the
uncompressed length $T$ and the number $s$ of input bits are
\begin{equation}\label{eq:common-length}
 T=(n+d\kappa)(\kappa+2)+d+1,\qquad s=n+1+2(d+1)\kappa.
\end{equation}
The latter counts the address, payload and all root pairs.
For fixed public parameters, the set $\cC\subseteq\bits T$ of distinct
attainable strings therefore has size at most $2^s$. A rank among these
strings would be short, but computing the rank could force the reduction
to enumerate the same set that the decoder searches.

We instead represent the elements of $K=\mathbb F_{2^t}$ by $t$ bits,
where
\begin{equation}\label{eq:field-width}
 t=s+\kappa+\lceil\log(T+1)\rceil .
\end{equation}
For $C\in\cC$ and $z\in K$, put
\[
  P_C(z)=\sum_{i=0}^{T-1} C[i] z^i,\qquad
  \cB_C=\{z\in K:\exists C'\in\cC\setminus\{C\},\ P_{C'}(z)=P_C(z)\}.
\]
Here $C[i]$ denotes a bit of the concatenated string, with the bits read in
a fixed order.

\begin{lemma}[Repair]\label{lem:repair}
For each $C\in\cC$, $|\cB_C|\le(|\cC|-1)(T-1)$ and
$|\cB_C|/|K|\le2^{-\kappa}$. Given a uniform $z\in K$, keep $z$ if
$z\notin\cB_C$, and otherwise use the first element of
$K\setminus\cB_C$ in a fixed order. Call the resulting value $z'$.
The pair $(z',P_C(z'))$ determines $C$ for every $z$.
\end{lemma}
\begin{proof}
Two distinct strings have different coefficient lists over $K$.
The nonzero difference polynomial has at most $T-1$ roots. Take the
union bound over distinct alternatives to the actual string and use
$2^t\ge 2^{s+\kappa}(T+1)$. Since $\kappa\ge1$ the complement of the
bad set is nonempty. At a selected good point the matching string in
$\cC$ is unique.
\end{proof}

\paragraph{Transmitted keys.}
The dealer sends the same pair $(z',P_C(z'))$ along with each party's
private seed. Since the channel identifies the role, a party recovers the
unique matching string by enumerating $\cC$ and then evaluates its share
as before. Several tapes may generate this same string, so only a collision
between distinct strings matters. On malformed inputs the decoder uses
a fixed default. The resulting algorithm is summarized in \cref{fig:recursive}.
\begin{figure}[tbp]
\centering
\begin{minipage}{.975\linewidth}
\hrule height .85pt\smallskip
{\small\bfseries\color{ink}Recursive root-sharing DPF}\par\smallskip\hrule\smallskip
\small
\textbf{Generate.} Make the outer tree for $(a,\beta)$, then make
one tree for each successive right root. Concatenate $C_0,\ldots,C_d$.\par
\textbf{Compress.} Draw $z\in K$ uniformly. Apply \cref{lem:repair}
and distribute $(z',P_C(z'))$ with the appropriate private seed.\par
\textbf{Evaluate.} Recover $C$ by exhaustive search. Party 0 evaluates
the left outer endpoint. Later parties compute the weights in
\eqref{eq:rightweight} and return \eqref{eq:leftweight} or $w_d(r_d)$.
\par\smallskip\hrule height .85pt
\end{minipage}
\caption{Algorithm 2 compresses one string shared by all parties.}\label{fig:recursive}
\end{figure}

\paragraph{Length.}
Substituting $d=m-2$ into \eqref{eq:field-width} gives the exact count
\[
 L_2=\kappa+2t=2n+(4m-1)\kappa+2\lceil\log(T+1)\rceil+2.
\]
To verify the constant in
\eqref{eq:root}, let $u=n+1+d\kappa$. Then
$T+1\le u(\kappa+3)$ and $\kappa+3\le2^{\kappa+1}$.
The elementary bound $2\lceil\log u\rceil\le u+1$ for positive integers
follows by checking the first three integers and then doubling the
intervals between consecutive powers of two. Thus
\[
  2\lceil\log(T+1)\rceil\le n+d\kappa+2\kappa+4.
\]
Substitution gives $\kappa+2t\le3n+6+(5d+9)\kappa
\le5(n+1+(d+2)\kappa)$. A short upper bound need not imply a saving
over an uncompressed key for every small parameter.

\subsection{Privacy with all common corrections exposed}
\begin{lemma}[Breaking links]\label{lem:links}
For a missing party $h$, the uncompressed view has distinguishing
advantage at most $(2n+4\min(d,h)\kappa)\delta$.
\end{lemma}
\begin{proof}
It suffices to hide role $h$ and give all other seeds and every correction
word to the test. Put $p=\min(d,h)$. Call the use of $r_{j-1}$ as the
target of tree $j$ a link, for $1\le j\le d$. In each challenge world
replace the targets of trees $p,p-1,\ldots,1$ in this order by a fixed
dummy seed, keeping the inner payload one.

Consider the change at tree $j$. The reduction samples the true prefix,
so it knows $r_{j-1}$ and the prefix's entire correlation with the
visible words. It submits $(r_{j-1},1)$ and the dummy pair to a fresh
single-endpoint challenge. If $j=h$, the left seed of this tree is
missing. The right endpoint suffices to generate all remaining descendants
honestly. If $j<h$, use the left endpoint. Either the next link has already
been replaced and the suffix can be sampled without the right seed, or
$j=d$ and the right seed belongs to the missing final party. These cases
give the exact desired joint views. In particular we never assume a seed
is uniform conditional on its public corrections.

After these changes, switch the outer message. When $h=0$ the right
endpoint generates the entire suffix. When $h>0$ the left endpoint
suffices, since link one has been replaced if it exists. Finally reverse
the changes in the second world. The bit-leaf bound gives $2n\delta$
for the central change and $2\kappa\delta$ for each of $2p$ link changes.
These are two averaged PRG tests at the center and four per replaced
link, one pair for each world.
\end{proof}

\begin{proof}[Proof of \cref{thm:rec}]
Correctness follows from \cref{lem:roots,lem:repair} and the length
calculation above. To transfer privacy, first use an independent initial
$z$ and send $(z,P_C(z))$ without repair. This is an efficient randomized
function of the uncompressed view given an efficient public field
representation. Incorporate it into the final test of \cref{lem:links}.
For either world, couple the repaired game to this game on the same
roots and $z$. They disagree with probability at most $2^{-\kappa}$ by
\cref{lem:repair}, even after conditioning on the actual common word.
Adding the two probabilities proves \eqref{eq:advroot}. The tests never
search for a good point or invert a fingerprint.
\end{proof}

\paragraph{Computation and security.}
For fixed $m$, before compression the dealer uses two path expansions per
level, or $2(n+d\kappa)$ calls. Enumerating the support can inspect $2^s$
inputs. A simple worst-case implementation of repair tests at most $2^t$
field points against this support. Decoding can scan that support once.
For evaluation after decoding, store $w_{j-1}$ and compute the next table
using \eqref{eq:rightweight}. Each full table uses $2^{2\kappa}$ inner
evaluations. These estimates explain why \cref{thm:rec} is a result
about communication. With $m$ fixed, $n\le\poly(\kappa)$ and efficient
public field arithmetic, the adversary reductions can sample the prefix
and suffix and compute the initial fingerprint in polynomial time.
A field basis and its reduction polynomial may be fixed publicly and
independently of the secret. No secret setup string is needed.

\subsection{Vector payloads}\label{sec:vector}
Let $\beta\in\F^\ell$ with $\ell\ge1$. Only the outer tree carries a
vector. Replace its final bit by
$w=\beta+\mathsf{Leaf}(s^0)+\mathsf{Leaf}(s^1)$, where $s^0,s^1$
are its terminal seeds. The inner trees keep the scalar payload one.
Equations \eqref{eq:leftweight} and \eqref{eq:rightweight} now multiply
vector weights by scalar bits. The proof of \cref{lem:roots} applies
coordinate by coordinate.

Fingerprint only the $T-1$ bits remaining after the outer terminal
correction is removed. This part depends on the address and the roots,
so its support has size at most $2^{s-1}$ independently of $\ell$.
Send $w$ separately in every key. With the field in \eqref{eq:field-width},
\cref{lem:repair} still applies, giving exactly $L_2+\ell$ bits per key.
For comparison, the direct vector version of Algorithm~1 replaces $B$
by $\ell B$ in \eqref{eq:edge}, since each response coordinate carries a
vector share.

For $\ell\le\kappa$, take $\mathsf{Leaf}$ to be the first $\ell$ seed
bits. The uniform hidden seed at the end of the path then masks all
coordinates. Otherwise use $R_\ell=\lceil\ell/(\kappa+2)\rceil$ base
expansions, emitting the blocks in \cref{cor:stretch} without the final
branching expansion. Each of the two outer endpoint hybrids incurs at
most $R_\ell\delta$ additional loss by replacing those blocks successively.
Here $\delta$ also covers these tests. Thus the bound in
\eqref{eq:advroot} increases by at most $2R_\ell\delta$ for long vectors
and is unchanged for short vectors. The common tag and the separate
correction are processed together in the adversary's view. The usual
computational interpretation requires $\ell$ polynomial in $\kappa$.

\FloatBarrier
\section{From points to comparisons and ranges}\label{sec:fss}

A function secret sharing (FSS) scheme for a family of functions gives
each party a key. At a public input $x$, the local outputs sum to the
value of the hidden function. Here the output space is $\F^\ell$,
$\ell\ge 1$, and the privacy game of \cref{def:dpf} compares any two
descriptions with the same public parameters. The coalition sees the
entire tuple of its keys. We use the black-box prefix decomposition
of Boyle, Gilboa and Ishai~\cite[Lemma~1]{BGI}. Keeping the \emph{actual}
domain of each prefix saves a factor of $n$ on the answer term of
Algorithm~1.

\subsection{A fixed schedule of point functions}
Let $N=2^n$, $n\ge 1$, and order bit strings as unsigned integers with
the most significant bit first. A distributed comparison function (DCF)
shares $D_{a,\beta}(x)=\beta\Ind{x<a}$ for a secret $n$-bit threshold
$a$ and a secret vector $\beta$. Write $x_{\le i}$ for the first $i$
bits and $a_{<i}$ for the first $i-1$. At width $i$, let $L(i)$ be
the per-party length of a DPF packet and $A(i)$ its two-message
advantage bound for the induced tests described below. These parameters
include the payload width and the fixed missing party $h$.

\begin{corollary}[Prefix sharing]\label{cor:prefix}
One dealer invocation suffices to share a comparison with perfect
reconstruction and full-threshold privacy. With independent tapes,
the per-party length $L_D$ and advantage bound $A_D$ are
\[
   L_D=\sum_{i=1}^n L(i),\qquad
   \Adv_D\le A_D:=\sum_{i=1}^n A(i).
\]
Sharing $\beta\Ind{a\le x\le b}$ for $a\le b$ takes $2L_D+L(n)$
bits per party and has advantage at most $2A_D+A(n)$.
\end{corollary}

\begin{proof}
At each width $i$ generate a point key for
$(a_{<i}\Vert 0,a_i\beta)$, including when the payload is zero.
Concatenate the keys in decreasing width, with public block boundaries.
Party $p$ evaluates block $i$ at $x_{\le i}$ and XORs its $n$ results.
The reconstructed value is
\[
  \sum_{i=1}^n a_i\beta\,\Ind{x_{\le i}=a_{<i}\Vert 0}
     = \beta\Ind{x<a}.
\]
Only the first differing bit can contribute, and it contributes precisely
when the bit of $x$ is zero and the bit of $a$ is one. Equal strings give
zero. For instance, for $a=1010$ the active prefixes are $0$ and $100$,
which partition the integers from $0$ through $9$.

Write $P_{b,\beta}(x)=\beta\Ind{x=b}$. For an inclusive range use
three independent sharings and add the local evaluations of
\[
         D_{a,\beta}(x)+D_{b,\beta}(x)+P_{b,\beta}(x).
\]
Below $a$ the two comparisons cancel. The point includes the right
endpoint even for $a=b$ or $b=N-1$. No test for a special endpoint
changes the number of packets.

For privacy, fix the two descriptions and the adversary's state.
Order all the component points, including the endpoint for an interval.
Switch one component at a time. At position $i$ the induced test samples
the switched prefix in the second world and the unswitched suffix in
the first, inserts the challenge view, and restores the public party and
packet order. The other tapes are independent of the challenge.
Thus the joint gap is bounded by the sum of the component gaps.
Averaging over the initial state preserves uniform bounds. For
Algorithm~2 the switches take place \emph{before} repair, as detailed
below. This qualification keeps the induced tests efficient.
\end{proof}

\subsection{Finite bounds for the two constructions}
Let $H=n(n+1)/2$. Use common upper bounds on generator gaps for all
component tests, including the surrounding simulations. All advantage
bounds can also be capped at one.

\paragraph{Directed edges.}
Choose one $k\ge1$ and the same $C=C(m,k)$ in \cref{thm:pir} for all
widths. Write $q_i,B_i$ for the resulting lengths, so $q_i\le Ci$ and
$B_i^k\le C2^i$. For vectors, replace each coefficient of $\beta c_p$
in \eqref{eq:shares} by an $\ell$-bit block. Use independent uniform
vector pads and contract the $B_i$ blocks against the same binary
response. Translation of one incident pad still couples an entire row.
A single endpoint hybrid masks the whole $\ell B_i$-bit leaf. Thus
with $\delta_i$ bounding the corresponding long-generator tests,
\begin{align*}
 L(i)&=2(m-1)\bigl(\kappa+q_i(\kappa+2)+\ell B_i\bigr),&
 A(i)&=4(m-1)(q_i+1)\delta_i .
\end{align*}
For a common long-generator bound $\delta$, $A_D\le
4(m-1)(CH+n)\delta$. For a common base-generator gap $\eta$,
one may instead put
$\delta_i=(1+\lceil\ell B_i/(\kappa+2)\rceil)\eta$
by \cref{cor:stretch}. The exact packet sum satisfies
\begin{equation}\label{eq:dcf-edge}
 L_D\le 2(m-1)\left(n\kappa+C(\kappa+2)H+
                  2\ell Ck(2^{\lceil n/k\rceil}-1)\right).
\end{equation}
Indeed, for $jk<i\le (j+1)k$ one has $B_i\le C2^{j+1}$.
Summing blocks of at most $k$ terms gives the geometric term.
Equivalently, $\sum_{i=1}^n2^{\varepsilon i}\le
N^\varepsilon/(1-2^{-\varepsilon})$. Taking $1/k\le\varepsilon$ gives
$O_{m,\varepsilon}(\kappa\log^2 N+\ell N^\varepsilon)$ bits.
If $N\le\kappa^c$ and $k\ge\max(1,c)$, each $B_i\le C\kappa$.
The last term inside the parentheses in \eqref{eq:dcf-edge} can then
be replaced by $\ell C\kappa n$. For one-bit payloads the two bounds
are $O_{m,\varepsilon}(\kappa\log^2 N+N^\varepsilon)$ and
$O_{m,c}(\kappa\log^2 N)$, respectively. The same orders hold for
closed intervals. Polynomial time here uses the fixed domain cap.

\paragraph{Recursive sharing.}
Let $d=m-2$, $p=\min(d,h)$ and
$T_i=(i+d\kappa)(\kappa+2)+d+1$.
Use the scalar encoding for $\ell=1$ and the separate vector
correction of \cref{sec:vector} otherwise. Put $u=0$ for $\ell=1$
and $u=\ell$ otherwise. Write $\rho=0$ for $\ell\le\kappa$ and
$\rho=\lceil\ell/(\kappa+2)\rceil$ otherwise. For base gap $\delta$,
\begin{align*}
 L(i)&=2i+(4m-1)\kappa+2\lceil\log(T_i+1)\rceil+2+u,\\
 A(i)&=(2i+4p\kappa+2\rho)\delta+2^{1-\kappa},\\
 L_D&\le 5\bigl(H+n(1+m\kappa)\bigr)+nu,\\
 A_D&=\bigl(2H+4np\kappa+2n\rho\bigr)\delta+n2^{1-\kappa}.
\end{align*}
Both comparisons and ranges use $O(\log^2 N+(m\kappa+\ell)\log N)$
bits per party, or $O(\log^2 N+m\kappa\log N)$ for one bit.

Generating the surrounding \emph{repaired} packets could take exponential
time. In each world couple the whole tuple to its unrepaired version
using the same tapes. Each component changes with probability at most
$2^{-\kappa}$ by \cref{lem:repair}. For $r$ point instances the two
couplings together cost at most $r2^{1-\kappa}$, already included in
the sum of the $A(i)$. In between, the reduction samples only raw trees
and initial fingerprints and uses \cref{lem:links} on the designated
component. No decoding, repair or collision search is needed by the
reduction. The computational interpretation assumes polynomially many
components of polynomial description length in $\kappa$ and the field
arithmetic of \cref{sec:recursion}. Local work can still be exponential.

\subsection{Sparse functions and bins}
Fix a public budget $t$. A sum of $t$ independent point sharings
represents a $t$-sparse multipoint function with $tL(n)$ bits per party
and advantage at most $tA(n)$. Pad unused slots with zero payloads.
For strictly increasing secret cuts $a_1,\ldots,a_t$ and secret values
$v_0,\ldots,v_t$, the function taking value $v_r$ when exactly $r$
cuts are at most $x$ equals
\[
              v_t+\sum_{j=1}^t D_{a_j,v_{j-1}+v_j}(x).
\]
Only terms $j>r$ survive and telescope. Independently share $v_t$ by
sampling $m-1$ uniform vectors and fixing the last to complete the XOR.
Every proper marginal is uniform, so this adds $\ell$ bits per party
and zero advantage. The total is $tL_D+\ell$ bits and advantage at most
$tA_D$. This covers one-dimensional threshold trees after sorting their
cuts. Each comparison uses $n$ point generations and $n$ point evaluations
per evaluating party. The interval, sparse and bin constructions use
$2n+1$, $t$ and $tn$, respectively, with the widths specified above.

\paragraph{Scope.}
The outputs are XOR shares in $\F^\ell$. In particular, taking $\ell=64$
does not implement additive sharing modulo $2^{64}$, where carries matter.
These reductions do not give general FSS for arbitrary circuits or
general homomorphic secret sharing.

\FloatBarrier
\section{Verification and experiments}\label{sec:verification}
\subsection{Machine-checked statements}
The \href{\artifacturl}{ShortKeyDPF repository} contains a
\href{\artifacturl/blob/main/PROOFS.md}{theorem index} linking the statements
below to the \href{\artifacturl/tree/main/lean}{Lean~4 proofs} and
\href{\artifacturl/tree/main/experiments}{experimental code}.
The replay script uses Lean 4.19.0 and the
matching mathlib release. It checks 349 named axiom reports and traces
the dependencies of every safe declaration in all 71 project modules.
The proof is organized around the quantifiers in \eqref{eq:short}.
Constants are chosen before the address length. The witness used by the
main existence theorem is built from the coverage proof and the finite
difference-constraint computation. There is no external PIR oracle or
assumed family of designs in this theorem.

\paragraph{What a test sees.}
For Algorithm~1 the decoder reads a sequence of fixed-width blocks in
public neighbor order. The formal view includes both halves of each
internal edge and just the appropriate endpoint on a crossing edge.
For Algorithm~2 the test reads a list of packets in the order of the
corrupted roles. The initial field point is not supplied separately.
In both cases the proof relates the encoded packets to the mathematical
view used by the reduction.

\paragraph{Checking the computation counts.}
A tree program in \code{EdgeWork} records one call for each long-generator
expansion. Running it gives the same result as evaluating a parsed packet.
The dealer makes $2m(m-1)(q+1)$ calls. One party makes
$2(m-1)2^q(q+1)$ calls when evaluating every path separately.
A second program passes both children of each expanded state to
the subtrees. \code{EdgeWork.serialized\_full} proves equality to the
original evaluation on parsed packets and \code{EdgeWork.full\_calls}
proves \eqref{eq:traversal}. These counts exclude PIR queries and
the public vectors $V_i$.
For Algorithm~2, \code{RootWork} records $2(n+d\kappa)$ raw generator
calls and a full grid of $2^{s+t}$ input--field pairs for exhaustive
collision search. Its cached evaluation proves equality with the
recursive output. With the initial table $w_0$ given, a full sweep for
the last party uses $d\,2^{2\kappa}$ inner-product summands. Stopping at
an earlier party cannot increase this count.

\paragraph{Finite loop bounds.}
In the cover search, visiting every candidate at every draw and
scanning all pairs, even those rejected by the majority test, visits
$sD_0n\,2^s\binom ng$ pairs. With $h$ incidences, the parity table
has $2^{s+h}$ entries and its subset transform uses $h2^{s+h-1}$
XORs for $h\ge1$. \code{PIRWork} checks these index counts.
A split needs $2^q$ rows, each returning all answer coordinates.
The cache of public vectors has $m2^q$ entries. The same tabulation
at width $n$ visits $N$ inputs in a direct one-bit PIR response.
\code{PIRWork.run\_spec} interprets each adaptive long-generator
program using base expansions and proves the factor $R_B+1$.

For a concrete full scan in Algorithm~2, put $P=2(n+d\kappa)$,
$S=2^s$ and $Q=2^t$, using \eqref{eq:common-length} and
\eqref{eq:field-width}. Count generator calls and Horner steps
separately. A Horner step multiplies the accumulator by the field
point and adds one bit, starting from zero. The dealer builds the
table once, retaining repeated words, and generates the actual word
separately. Hashing both words at each of the $SQ$ pairs and the
chosen word once more costs $(S+1)P$ generator calls and $(2SQ+1)T$
Horner steps. Decoding by a full scan costs $SP$ calls and $ST$
steps. Party zero then uses $n$ calls. Any other party uses at most
$2^\kappa n+d2^{2\kappa}\kappa$ additional calls, including $w_0$.
\code{RootCost} checks these counts. With separate vector corrections
the candidate table has $2^{s-1}$ records. A long leaf adds $2R_\ell$
calls for the actual outer mask and $2^\kappa R_\ell$ for a full
initial weight table. These counts exclude memory access and ordinary
bit arithmetic.

\begin{table}[tbp]
\centering\small
\caption{Selected finite results and their Lean declarations.}\label{tab:lean}
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Mathematical step & Lean declarations \\
\midrule
\Cref{lem:weights,lem:ties,lem:cells} and \eqref{eq:invert}
 & \code{Cells.witness}, \code{ShiftPIR.offsets},
 \code{Cells.sample}, \code{Cells.direct\_eq} \\
Strict constraints and weights & \code{Cells.BF.correct}, \code{Cells.BF.witness} \\
\Cref{lem:shift,lem:pair} & \code{ShiftPIR.shift\_identity}, \code{Cells.direct\_pir},
 \code{ShiftPIR.pir\_private} \\
\Cref{lem:cover,lem:split} & \code{LiftPIR.cover\_exists}, \code{LiftPIR.answer\_budget}, \code{Paper.short\_two},
 \code{LiftPIR.Scheme.splitServer} \\
\Cref{thm:pir}, including padding and counting &
 \code{Paper.short}, \code{Paper.short\_at}, \code{LiftPIR.AvailableAt.lower} \\
\Cref{lem:tree,cor:stretch} & \code{VectorTree.correct}, \code{VectorSecurity.single\_key},
 \code{EdgeStretch.privacy} \\
\Cref{thm:edge} on bit strings &
 \code{EdgeResult.full}, \code{EdgeWire.parse\_send}, \code{EdgeDirect.security} \\
\Cref{lem:roots,lem:repair,lem:links} &
 \code{NestedDPF.correct}, \code{CW.bad\_scaled}, \code{CW.repair\_good},
 \code{CoinsProof.joint\_bound} \\
\Cref{thm:rec} on bit strings &
 \code{Verified.exists\_scheme}, \code{Budget.key\_exact}, \code{Budget.key\_bound},
 \code{RootPaper.wire\_advantage} \\
\Cref{cor:pir} for both schemes &
 \code{EdgeResult.full}, \code{EdgeResult.pir\_privacy},
 \code{RootPaper.pir\_correct\_wire}, \code{Verified.pir\_bits},
 \code{RootPaper.pir\_advantage} \\
\bottomrule
\end{tabularx}
\end{table}

The security statements in \cref{tab:lean} quantify over finite distinguishers. They account for
the probability of repair, both choices of endpoint and the full joint
view. In the recursive construction a nonempty list of challenges
represents a uniform adversary tape, with repetitions retaining their
multiplicity. The PRG hypotheses bound the gaps of the tests
constructed by the reductions. In particular the
reduction is meaningful for computationally bounded observers.

\paragraph{Comparisons and ranges.}
For \cref{sec:fss}, \code{PrefixFSS} proves the prefix identity and
reconstruction of comparisons, closed intervals, sparse sums and bins
for any correct vector DPF. \code{FSSWork} checks the task lists,
their point calls and the packet lengths. \code{FSSLength.available}
selects verified bit schemes for all widths and bounds the sum using
groups of $k$ widths. \code{FSSLength.root\_bound} treats the separate
correction as an extra bit count. \code{FSSHybrid.cut} identifies each
hybrid step with a single challenge. \code{FSSHybrid.repaired} bounds
the two couplings and the intervening hybrid for independent finite
tapes, given single-component bounds for the embedded tests.

\paragraph{Boundary of the formalization.}
The kernel checks finite mathematical statements. The arbitrary-length
theorem \code{Paper.short\_at} is for PIR. The bundled DPF theorem
\code{EdgeResult.full} uses $2^n$ addresses, with zero padding to cover
other lengths in the text. For \cref{sec:vector},
\code{Budget.vector\_budget} verifies the length inequality.
The security proofs for vector extensions, the reuse of public vectors,
the conversion of each concrete DPF to the generic FSS interfaces and
the privacy of the additive constant in the bin construction are paper
arguments. The Lean proof of bin reconstruction takes a correct sharing
of that constant as input. The claims about
polynomial time follow from the algorithms and counts in the text,
under the usual implementation of finite arrays, binary integers and
field arithmetic. The proof uses finite bijections for some encodings.
In the time analysis we use direct indexing and a public field basis. We do not formalize a machine model for probabilistic
polynomial time, assume the security of a particular hash function, or
verify that Python executes the Lean definitions. The artifact reports
the dependencies of named theorems on Lean's axioms. For the separate
comparison in \cref{app:fold}, the final paragraph of that appendix
lists the additional hypotheses and the parts checked in Lean.

\subsection{Finite checks}
Two independent computations of the parity table use rational comparison
cells and integral difference constraints, respectively. The second
takes an upper subset transform. The counts in \cref{tab:parity} range over every
active subset of each example. An event is a choice of prescribed wins
on active incidences. A projection check compares two entire parity
histograms.
\begin{table}[tbp]
\centering\small
\caption{Exhaustive checks of the parity weights, summed over active sets.}\label{tab:parity}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Groups & Positions & Events & Cells & Cells with top ties & Projections\\
\midrule
1&2&3&2&0&3\\
2&4&45&8&2&9\\
3&6&4,913&94&50&27\\
4&4&1,125&646&315&81\\
5&10&1,419,857&4,312&3,735&243\\
\midrule
\multicolumn{2}{@{}l}{Total}&1,425,943&5,062&4,102&363\\
\bottomrule
\end{tabular}
\end{table}

The counts refer to the restricted comparisons needed by each active set.
All upper-event bits and all exact weights agreed. Twenty-eight cells
contained a top tie of at least three competitors. Merely forbidding
two demands at the same position would be insufficient. Negative cycles
ruled out 28,695 further demand patterns.

\paragraph{Retrieval and directed edges.}
Two compact examples have $(n,q_0,B)=(6,48,22)$ and $(10,80,176)$.
A separate three-server test splits a protocol of lengths $(6,4)$
using one of lengths $(12,22)$. It enumerates the four possible targets
and $2^{18}$ pairs of query tapes per target. In all 1,048,576 cases it
checks reconstruction on every unit database and compares the three
joint two-server query histograms across targets. For the same setting
the test of the vector compiler evaluates both payloads at all four
addresses for each target, checking 32 bits. The small implementation
can omit padding on the retained server.

A separate byte-level test keeps the padding, uses the stretch in
\cref{cor:stretch} and fixes $\kappa=128$, $q=12$ and $B=88$. With
one deterministic tape per address--payload pair, it generates each
party's 888-byte packet and decodes that packet independently. The test
checks all 196,608 combinations of an edge, an evaluation query and
a secret. For $\beta=1$ it retrieves each of the four indices from all
16 possible databases. Every transcript has $3\cdot 7{,}104+3=21{,}315$
bits. On a database this small, sending all four bits would plainly
be cheaper. The example tests the format and the decoder.

\paragraph{Root recursion.}
The tree tests check 9,344 uniform-branch cases and 64 exact rational
hybrid identities. A fingerprint example enumerates 4,096 field elements
for 64 distinct words. Its worst collision count for a fixed word is 58
against a union bound of 630. Small tests with three through five
parties exercise repair on deliberately selected bad points. The combined
end-to-end tests check 245,760 output bits, including a separate case
with 66 raw correction bits encoded by two 32-bit field elements.
Small seeds and SHAKE-based expansions are used solely to exercise
identities. These observations provide no empirical estimate of PRG
advantage.

\paragraph{Traversal and vector checks.}
For $m=2,3,4$ and $(q,B,\kappa)=(12,88,128)$, comparing one party's
endpoint trees at all leaves gave $49{,}152$ matching outputs.
Sharing prefixes reduced the total long-output calls over these tests
from $638{,}976$ to $98{,}292$. With $n=\kappa=2$, two- and five-bit
payloads, and the same party counts, the separate vector experiment
checked $2{,}515{,}968$ outputs over every target, root tape, payload
and evaluation point. It deliberately began at the colliding field
point zero to exercise repair.

\paragraph{Prefixes and intervals.}
For three parties, $1\le n\le5$ and $\ell\in\{1,3\}$, a test uses
XOR-shared tables as a reference DPF. It enumerates all inputs,
payloads, thresholds and ordered endpoint pairs $a\le b$. The
$13{,}640$ comparisons and $194{,}060$ closed intervals all reconstructed
correctly, including zero payloads and the maximal endpoint.
This tests the composition independently of either compressed DPF.

\subsection{Open questions}
\paragraph{Explicit covers.}
The bipartite graph with groups on the left and positions on the right
must connect every strict majority to all but fewer than $g$ positions.
Can an explicit unbalanced disperser meet these parameters with degree
$O(k\log^2(2k))$ and reduce public cover construction to $\poly(\log N)$
time for fixed $k$? This would address cover selection. The separate
parity table in \cref{sec:parity} would still require work.

\paragraph{Direct shifts for more servers.}
At the next split, an outer constant $C$ forces the inner construction
to use exponent parameter $2kC$. Iterating this substitution leads to
a tower of constants. Can a single shift identity for $m$ servers with
privacy against $m-1$ avoid that recurrence? Even for two servers, can
the upload multiplier be polynomial in $k$?

\paragraph{Efficient local evaluation.}
Can Algorithm~1 compute \eqref{eq:fold} without visiting the entire
query alphabet? In Algorithm~2 both the recovery of the common word
and the sums over possible roots present obstacles to efficient
evaluation at additive key length.

\clearpage
\appendix
\crefalias{section}{appendix}
\section[Direct folding for PIR]{Information-theoretic PIR by direct folding}\label{app:fold}
This appendix explains why a small total communication bound alone
does not justify the enumeration in \eqref{eq:fold}. We analyze a direct
variant of the method in \cite[Sections~2--3]{ZPIR} using individual
address bits. The local identity in \cite[Lemma~2.2]{ZPIR} combines
Ragavan's row polynomials and homogenization identity~\cite[Theorem~5.3
and Lemma~5.6]{Ragavan} with a variant of the masked products of
Ball, Podolskii and Prior~\cite[Appendix~A.2.2, equation~(44)]{BPP}.
The explicit schedule below already sends too many bits to enumerate
all queries in polynomial time. This observation concerns that schedule
and our compiler. It does not rule out other ways to compile PIR.
We claim no improvement to Zyskind's total communication bound.

\paragraph{Parameters and goal.}
Take $N=2^n$, $n\ge1$, $m\ge2$ and number the servers $1,\ldots,m$
in this appendix. Put
\[
 d_*=(10m+1)(n+1),\qquad
 K_0=\max\{96,\lceil8\log d_*\rceil\},\qquad
 R_\star=96\lceil\log(n+1)\rceil .
\]
Using the cited row theorem, the following one-round protocol has
perfect reconstruction and privacy against any $m-1$ servers. If $U_{\rm tot}$
counts all query bits and $B$ bounds each server's answer length, then
\begin{equation}\label{eq:direct-size}
 U_{\rm tot}\le mn(1+2n)^{R_\star\binom m2},\qquad
 B\le\left(\sum_{r=0}^{\min(n,K_0-1)}\binom nr\right)^{m-1}.
\end{equation}
Thus $U_{\rm tot}+mB=2^{O_m((\log(n+2))^2)}$. The protocol uses no cryptographic
assumption. Its proof uses an external algebraic theorem.

\subsection{The fixed queries}
The client uniformly XOR-shares the address $a=X_1+\cdots+X_m$ by
sampling the first $m-1$ strings independently and setting the last one
to complete the sum. List $\Gamma_i$ initially consists of the $n$ bits of
$X_i$. For each $j=2,\ldots,m$, process each $i<j$ in increasing order.
For this pair perform $R_\star$ passes. Freeze the old list $\Gamma_i$ at the
start of each pass. For every old label $\gamma$ and coordinate
$\ell\in[n]$, append the following bits to the respective lists:
\[
 \Gamma_i:\ p_{\gamma\ell},\qquad
 \Gamma_j:\ y_{\gamma\ell}=p_{\gamma\ell}+(1+X_{j,\ell})\gamma .
\]
Each pad is a fresh independent uniform bit, indexed also by the pair
and pass. All labels of a pass are sent, independent of which terms
use them. The client constructs every list locally before sending one
query per server. A pass is a step in query generation.

\paragraph{Privacy.}
The initial visible shares are jointly uniform. With both endpoints
visible the new entries are computed from the visible state and fresh
pads. With only $i$ visible the new entries are just pads. With only $j$
visible, even conditional on the entire old state, the new entries are
a uniform array translated by a fixed array. Induction gives the same
joint distribution for every target. Equivalently, couple the initial
shares by changing only a missing share, then translate fresh pads to
preserve the visible masked bits when the source is hidden. This
triangular change is invertible.

\subsection{One pass of degree reduction}
Let $u=X_j$, let $S\subseteq[n]$ have size $k\ge K_0$, and let
$b_1,\ldots,b_d$ be old labels of server $i$ with $1\le d\le d_*$.
We separate a product $u^S\prod_t b_t$ into a term local to $j$ and
a residual of lower degree in $u$. Set $h=\lfloor k/48\rfloor$ and
$Q=2^k-1$. For an integer $v$, let $\wt(v)$ count its binary ones,
and for an exponent vector $A$ let $|A|=\sum_t A_t$.

\paragraph{Algebraic input.}
By \cite[Definition 5.2 and Theorem 5.3]{Ragavan} an ordinary polynomial
$P(Z)=\sum_A p_A Z^A$ over $\F$ has degree at most $2^{24h}d^3$
and $\sum_t\wt(A_t)\le d+8h$ for each nonzero term. It can be chosen
so that for every Boolean $b$, the expansion
$P(Z+b)=\sum_V c_V(b)Z^V$ has $c_0(b)=\prod_t b_t$ and
$c_V(b)=0$ whenever $0<\wt(|V|)<h$. These conditions concern ordinary
exponents before any Boolean reduction. Here
$24h+3\log d\le k/2+3k/8=7k/8$, so $\deg P<Q$.

\paragraph{Separation.}
Fix a binary basis $(e_\ell)_{\ell\in S}$ of $\mathbb F_{2^k}$ and
a binary linear map $\pi$ to $\F$ with $\pi(1)=1$. Set
\[
 z=\sum_{\ell\in S}e_\ell(1+u_\ell),\qquad
 E_t=\sum_{\ell\in S}e_\ell p_{b_t\ell},\qquad
 Y_t=\sum_{\ell\in S}e_\ell y_{b_t\ell}=E_t+zb_t .
\]
Server $j$ can compute $A_j=\pi(\sum_A p_A z^{Q-|A|}Y^A)$.
Expand the powers after substitution and collect equal powers of $E$.
This gives $\pi(\sum_V c_V(b)z^{Q-|V|}E^V)$ even at $z=0$, since no
division is used. Because $z^Q=1+u^S$, we obtain
\begin{equation}\label{eq:direct-pass}
 u^S\prod_t b_t
 = A_j+\underbrace{\prod_t b_t+
   \pi\left(\sum_{V\ne0} c_V(b)z^{Q-|V|} E^V\right)}_{\text{residual}} .
\end{equation}
In particular the unmasked product in the residual is essential.

The residual has $u$-degree at most $k-h$. Indeed,
$\wt(Q-|V|)=k-\wt(|V|)$ and a Frobenius power of a binary affine form
is affine in its bits. Its degree in old labels and pads together is at
most $d+8h$, since each binary digit of an exponent in $P$ supplies one
factor linear in those bits with $u$ fixed. Before substitution the
local term $A_j$ has degree at most $k+d+8h$ in the receiver's labels.
These bounds hold after collecting terms in the unique multilinear
representation on bits. For $d=0$ send the term $u^S$ directly to the
local expression for $j$ without introducing a residual.

\subsection{Successive shares and decoding}
Start with the multilinear representation of the database function
$D(X_1+\cdots+X_m)$. Its coefficients depend linearly on $D$. Before
inserting server $j$, each term, apart from its database coefficient,
has the form
\[
 \left(\prod_{\ell=2}^{j-1}X_\ell^{T_\ell}\right)
 M(\Gamma_i)\,X_j^S\prod_{\ell=j+1}^m X_\ell^{S_\ell},
 \qquad i<j,\quad |T_\ell|<K_0 .
\]
Here $M$ is a monomial in one server's labels. For $j=2$ take $i=1$.
The prefix factors are reserved for the client. They are tracked
separately even if a factor also appears in the local monomial.

During the passes for $(i,j)$, apply \eqref{eq:direct-pass} to terms
of this owner with $|S|\ge K_0$. Terms transferred to $j$ finish this
insertion with $T_j=\varnothing$. Expand each residual in $X_j$ and
continue at $i$. For a remaining support of size below $K_0$ set
$T_j=S$. All monomials in a pass use the same queries.
The splitting rules use formal labels, so a server can determine which
terms to evaluate without the other servers' label values.

On a continuing branch, $k$ drops by at least $\lfloor k/48\rfloor
\ge k/96$. Since $(95/96)^{96}<1/2$, $R_\star$ passes suffice. The gaps along
one branch sum to at most $n$ in each insertion, including the last gap
if it transfers. The local degree increases by at most $8n$ for the
gaps, plus at most $n$ on the sole transfer. Starting at degree at most
$n$, this stays below $d_*$ and justifies each invocation of the row
theorem. The displayed form is therefore preserved with one more share
in the prefix.

\subsection{Answer length and a three-server comparison}
For each tuple $T=(T_2,\ldots,T_m)$ of small supports, server $i$ sends
the sum $A_{i,T}$ of its final local terms, including database coefficients.
Empty slots contain zero. The client computes
\[
 \sum_T\left(\prod_{j=2}^m X_j^{T_j}\right)\sum_{i=1}^m A_{i,T}
 = D(a).
\]
The identity follows term by term, proving perfect correctness.
Answers are linear in the database and reconstruction is linear in the
answers. The tuple count gives the bound on $B$ in \eqref{eq:direct-size}.
Each pass adds at most twice $n$ times the current total label count,
which gives the bound on $U_{\rm tot}$. Conversely, in this literal schedule
the first server alone has at least $n(1+n)^{R_\star}$ labels after the first
pair. This explains why this version does not provide logarithmic upload.

\paragraph{Three servers.}
The literal upload can be counted exactly. Write $A=(1+n)^{R_\star}$.
Each pass multiplies the old server's list length by $1+n$ and adds
the same number of new bits to each endpoint. After processing $(1,2)$
both servers hold $nA$ labels. Processing $(1,3)$ and $(2,3)$ therefore
gives the three query lengths
\[
 q_1=q_2=nA^2,\qquad q_3=n+2nA(A-1).
\]
Each answer is indexed by two small supports, one from $X_2$ and one
from $X_3$. Consequently both the total upload and the total communication
have order $2^{\Theta((\log(n+2))^2)}$ in this implementation. This estimate includes all scheduled pads.
In \eqref{eq:fold}, enumerating the $2^{q_1}$ possible addresses now
takes superpolynomial time in $N$. With the short queries of
\cref{thm:pir} the same enumeration takes at most $N^C$ steps.

\paragraph{Verification boundary.}
\code{PIRPrivacy} proves the joint query coupling for every fixed schedule,
the degree recurrences, and reconstruction and size bounds given the
corresponding representation, local identities, support limits and
schedule bounds. Its original dictionary uses ordered coordinate lists.
\code{FoldCost} constructs the fixed schedule and counts the actual
query bits, including the exact three-server formula above. It proves
\eqref{eq:direct-size} for the tuple dictionary and verifies decoding
given the representation, projected identities and canonical small
support blocks. \code{PIRRow.fold\_from\_words} verifies the field identity given the
translation identity, degree bounds, encoding and projection. The
existence of the row polynomial and the assembly of a valid global
expansion are outside these Lean results. The accompanying test checks
a five-bit example with 32 independent database coefficients and 26,694
output terms. A separate small schedule checks all three visible pairs
over 262,144 states. Neither test is an asymptotic proof.

\clearpage
\phantomsection

\phantomsection\addcontentsline{toc}{section}{AI disclosure}
\section*{AI disclosure}
\small
In December 2026, the author set the research direction and goals and
used \emph{GPT-6.3 Astra} (the project's name for the assistant accessed
via OpenAI Codex) to develop the original ideas, perform the mathematical
derivations and calculations, write and run the experimental code,
write the Lean~4 proofs, and draft the manuscript. The author lightly
edited the presentation and formatting with feedback from
\emph{GPT-6.3 Astra} and \emph{Gemini 4 Neon}. The Lean~4 kernel verified
the finite statements of Theorems~\ref{thm:pir},
\ref{thm:edge}, and~\ref{thm:rec}, including the security reductions for
one-bit payloads, as detailed in Section~\ref{sec:verification}.
For FSS, Lean checked reconstruction, finite cost bounds and generic
hybrids. Applying these hybrids to the two protocols and proving
vector-payload security are paper arguments.
The repository records the source checks for all 18 references.
The author oversaw the project and takes full responsibility for the
accuracy of the paper and this submission. All cited constructions and
prior results are due to their respective authors.

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{Zys26d}
\fontsize{9.5}{11.2}\selectfont
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}
\setlength{\itemsep}{3.5pt}
\bibitem[BPP26]{BPP} Marshall Ball, Vladimir Podolskii and Morgan Prior.
\href{https://arxiv.org/abs/2612.15483v1}{Quasipolynomial-size private
simultaneous messages, improved PIR and LDC}. Preprint,
arXiv:2612.15483v1, 2026.

\bibitem[BI01]{BI} Amos Beimel and Yuval Ishai.
\href{https://www.cs.umd.edu/~gasarch/TOPICS/pir/unified.pdf}{Information-theoretic
private information retrieval: A unified construction}.
\emph{ICALP}, LNCS 2076, 912--926, 2001.

\bibitem[BBC$^{+}$21]{Poplar} Dan Boneh, Elette Boyle, Henry Corrigan-Gibbs,
Niv Gilboa and Yuval Ishai.
\href{https://eprint.iacr.org/2021/017}{Lightweight techniques for private
heavy hitters}. \emph{IEEE Symposium on Security and Privacy}, 2021.

\bibitem[BGI15]{BGI} Elette Boyle, Niv Gilboa and Yuval Ishai.
\href{https://www.iacr.org/archive/eurocrypt2015/90560300/90560300.pdf}{Function
secret sharing}. \emph{EUROCRYPT}, 2015.

\bibitem[BGI16]{BGI2} Elette Boyle, Niv Gilboa and Yuval Ishai.
\href{https://eprint.iacr.org/2018/707}{Function secret sharing:
Improvements and extensions}. \emph{ACM CCS}, 2016. Full version,
IACR Cryptology ePrint Archive, 2018/707.

\bibitem[CGKS98]{CGKS} Benny Chor, Oded Goldreich, Eyal Kushilevitz and
Madhu Sudan. \href{https://doi.org/10.1145/293347.293350}{Private information
retrieval}. \emph{Journal of the ACM} 45(6), 965--982, 1998.

\bibitem[COP26]{COP} Kelong Cong, Emmanuela Orsini and Erik Pohle.
\href{https://eprint.iacr.org/2026/1942}{Improved multi-party distributed
point functions from oblivious tensor evaluation}.
IACR Cryptology ePrint Archive, 2026/1942, 2026.

\bibitem[CBM15]{Riposte} Henry Corrigan-Gibbs, Dan Boneh and David Mazi\`eres.
\href{https://crypto.stanford.edu/~dabo/pubs/abstracts/riposte.html}{Riposte:
An anonymous messaging system handling millions of users}.
\emph{IEEE Symposium on Security and Privacy}, 2015.

\bibitem[Ds17]{Floram} Jack Doerner and abhi shelat.
\href{https://acmccs.github.io/papers/p523-doernerA.pdf}{Scaling ORAM
for secure computation}. \emph{ACM CCS}, 2017.

\bibitem[GI14]{GI} Niv Gilboa and Yuval Ishai.
\href{https://www.iacr.org/archive/eurocrypt2014/84410245/84410245.pdf}{Distributed
point functions and their applications}. \emph{EUROCRYPT}, 2014.

\bibitem[GWW25]{GWW} Aarushi Goel, Mingyuan Wang and Zhiheng Wang.
\href{https://eprint.iacr.org/2025/1074}{Multiparty distributed point
functions}. \emph{CRYPTO}, 2025. IACR Cryptology ePrint Archive, 2025/1074.

\bibitem[Rag26]{Ragavan} Seyoon Ragavan.
\href{https://hexagonmath.org/2612.01006v2}{Doubly-efficient 2-server
PIR with quasi-polylogarithmic communication}. Preprint, Hexagon
2612.01006, version 2, 2026.

\bibitem[SGZ$^{+}$26]{Shi} Elaine Shi, Tianyao Gu, Xuanye Zheng, Yue Yang,
Yiping Liu and Yucheng Fu.
\href{https://eprint.iacr.org/2026/1970}{Multi-party distributed point
functions, revisited}. IACR Cryptology ePrint Archive, 2026/1970, 2026.

\bibitem[YS26]{YS} Yue Yang and Elaine Shi.
\href{https://eprint.iacr.org/2026/3301}{Multi-party distributed point
functions from bilinear groups}. IACR Cryptology ePrint Archive,
2026/3301, 2026.

\bibitem[Zys26a]{ZDPF} Guy Zyskind.
\href{https://eprint.iacr.org/2026/3180}{Multiparty distributed point
functions with $o(\sqrt N)$ keys from black-box groups}.
IACR Cryptology ePrint Archive, 2026/3180, 2026.

\bibitem[Zys26b]{ZPIR} Guy Zyskind.
\href{https://hexagonmath.org/2612.02062v1}{Quasi-polylogarithmic
multi-server PIR at the cost of two}. Preprint, Hexagon 2612.02062,
version 1, first posted
14 December 2026.

\bibitem[Zys26c]{ZFast} Guy Zyskind.
\href{https://hexagonmath.org/2612.02388v1}{Doubly-efficient multi-server
PIR with $2^{O((\log\log n)^2)}$ communication}. Preprint, Hexagon
2612.02388, version 1,
first posted 15 December 2026.

\bibitem[Zys26d]{ZOWF} Guy Zyskind.
\href{https://eprint.iacr.org/2026/3351}{Breaking the square-root barrier
for full-threshold multiparty DPFs from one-way functions}.
IACR Cryptology ePrint Archive, 2026/3351, 2026.
Initial version received 13 December, revised 18 December 2026.
\end{thebibliography}
\end{document}